\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\definecolor{linkblue}{RGB}{0,0,114}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksdepth=2]{hyperref}
\hypersetup{pdfauthor={Yexu Xing},
 pdftitle={Quiver A-polynomials and hyperbolic knots}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\T}{\mathbb C^\times}
\newcommand{\one}{\mathbf 1}
\newcommand{\Sat}{\operatorname{Sat}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\ini}{\operatorname{in}}
\newcommand{\Roots}{\mathcal R}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Man}{\mathcal M}
\newcommand{\red}{\mathrm{red}}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Qbar}{\overline{\QQ}}
\newcommand{\mx}{\mathsf X}
\newcommand{\my}{\mathsf Y}
\title{Quiver $A$-polynomials and hyperbolic knots}
\author{Yexu Xing}
\date{}
\begin{document}
\makeatletter
{\centering{\LARGE\@title\par}\medskip{\large\@author\par}}
\makeatother
\smallskip
\begin{abstract}
We construct hyperbolic ribbon knots of arbitrarily large volume
whose $A$-polynomials, specialized at either meridian eigenvalue
$M=\pm1$, have any prescribed finite list of nonzero algebraic
roots with prescribed lower bounds on their multiplicities.
Each list comes from one unweighted symmetric quiver with strictly
positive adjacency matrix. For a general symmetric quiver we factor
the edge polynomials of the full resultant into binomials and prove
that all edge roots are roots of unity exactly when all vertex
weights are roots of unity. For weights of common exponent $N$,
the coordinate symbol in Milnor $K_2$ on a factor of multiplicity
$e$ has order dividing $Ne$, a sharp bound. Write $B$ for the
squarefree part of the resultant. For such weights and an integer
$n$, one hyperbolic ribbon knot $K$ satisfies
$B(X,Y)\mid A_K(XY^n,Y)$ if and only if $B$ is coprime to
$X^2Y^{2n}-1$. We determine the least degrees for diagonal realization.
For every knot, we compute the centralizer of the meridian in
the Brumfiel--Hilden algebra. The resulting regular longitude
coefficient measures the poles above missing boundary values and
extends the deformed peripheral map of Berest and Samuelson at
$q=-1$ to the entire character scheme.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

Every element of a knot group is a product of conjugates of
the meridian and its inverse. If a representation into
$\mathrm{SL}_2(\mathbb C)$ has meridian
eigenvalue $1$ or $-1$, the preferred longitude also has
eigenvalue $1$ or $-1$. The $A$-polynomial records the closure of
the boundary eigenvalue image. At the same two meridian values,
this closure can contain any prescribed finite set of nonzero
algebraic longitude values, even for a single hyperbolic ribbon knot.
We account for the discrepancy by a trace function that is regular
on the character variety and has a pole on each branch approaching
one of the missing values.

We obtain these values by constructing plane curves from symmetric
quivers. Eliminating the auxiliary variables in the Nahm equations
gives a second $A$-polynomial. We first determine when its entire
reduced curve can occur in the boundary curve of one knot.
We then choose a quiver whose curve has the required local
branches in the standard meridian and longitude coordinates.
The arithmetic of the edge roots controls the first step.
The second step requires control of all components of the
resultant, including those that could arise as limits of systems.

\subsection{The full resultant}

Fix an integer $m\geq1$ and a symmetric matrix $C\in\ZZ^{m\times m}$.
A quiver is a directed graph, with loops and multiple arrows allowed.
For a quiver, $C_{ij}$ counts the arrows from vertex $i$ to vertex $j$.
We also allow negative entries by working with Laurent polynomials.
Unless otherwise specified, vertex indices run from $1$ to $m$.
Write $\T=\CC\setminus\{0\}$. Let $e_1,\ldots,e_m$ be the standard
basis of $\ZZ^m$ and put $\one=\sum_i e_i$. We write $C_i$ for
row $i$ of $C$, regarded as an exponent vector. For $z\in(\T)^m$
and $a\in\ZZ^m$ write
$z^a=\prod_{i=1}^m z_i^{a_i}$, with the same convention for other
tuples. Exponent vectors are columns in matrix products.
Set $\epsilon_i=(-1)^{C_{ii}}$. With vertex weights
$\lambda=(\lambda_1,\ldots,\lambda_m)\in(\T)^m$, the equations are
\begin{equation}\label{eq:system}
 F_0=Y-z^\one=0,\qquad
 F_i=1-z_i-\epsilon_i\lambda_i X z^{C_i}=0
 \quad(1\leq i\leq m).
\end{equation}
We eliminate $z\in(\T)^m$, keeping $X,Y$ as plane coordinates.
We study the resulting curve in $(\T)^2$ and allow $X=0$ when
discussing its germ at $(0,1)$.

Unless stated otherwise, closures are Zariski closures. Take the supports $S_0=\{0,\one\}$ and $S_i=\{0,e_i,C_i\}$ for
$1\leq i\leq m$. Attach one independent coefficient to each distinct
exponent in each row. In this coefficient space the closure of the
systems with a common torus root is an irreducible hypersurface
(Lemma~\ref{lem:incidence}). Its irreducible equation $R$, normalized
over $\ZZ$ with relatively prime coefficients, is the sparse resultant,
unique up to sign. Substitute the coefficients in~\eqref{eq:system}, first
adding coefficients at coincident exponents. The full quiver $A$-polynomial is
\begin{equation}\label{eq:A}
 A=A_C(\lambda;X,Y)=R(F_0,F_1,\ldots,F_m).
\end{equation}
We keep all factors with their multiplicities, including those
arising from limits of systems. A \emph{torus lift} of $(X,Y)$ is a
tuple $z$ of nonzero coordinates satisfying~\eqref{eq:system}
over the field in question.
A factor can have no lift at its generic point, even over an
algebraic closure of its function field
(Section~\ref{sec:nolift}). Section~\ref{sec:nahm} derives the
branch through $X=0$, $z=\one$ from the quiver series.

Noshchenko studied the arithmetic of this polynomial under the
specialization $x_i=\lambda_iX$ of the vertex variables $x_i$~\cite[Conjecture~4.1]{N},
\cite[Conjecture~2.3.1]{Thesis}. We follow equations (1.4)--(1.6)
and Definitions~4.1 and~4.3 of the arXiv version of~\cite{N}.
We call $\lambda=\one$ the \emph{unweighted specialization}.
The term \emph{principal specialization}
in~\cite[p.~30 and (2.47)]{Thesis} also covers general
$x_i=\lambda_iX$. The coefficient signs in~\cite[(4.8), (4.10)]{N}
replace each $\lambda_i$ in~\eqref{eq:system} by $-\lambda_i$,
which preserves both weight criteria below.

\subsection{Edge coordinates and the weight criterion}

The Newton polygon of a Laurent polynomial in $X,Y$ is the
convex hull of its exponent pairs with nonzero coefficients.
Let $\mathcal P$ be this polygon for $A$, with the $\lambda_i$
regarded as indeterminates. The support of $A$ thus consists of the pairs
$(a,b)$ for which the coefficient of $X^aY^b$ is a nonzero
polynomial in the weights.
For an edge $E$ of this polygon let $(r,s)$ be its primitive inward
normal, so $ra+sb$ is minimized on $E$ and $\gcd(|r|,|s|)=1$.
Let $(a_E,b_E)$ be the endpoint from which $(s,-r)$ points along $E$.
Write the sum of terms on $E$ as
\begin{equation}\label{eq:edge}
  \ini_{r,s} A=X^{a_E}Y^{b_E}F_E(\lambda,T),\qquad T=X^sY^{-r}.
\end{equation}
We call $F_E$ the edge polynomial and its nonzero roots the
edge roots. The exponent of $T$ counts primitive lattice steps,
including steps across missing monomials (Section~\ref{sec:examples}).
Reversing the direction inverts the edge roots. We use the same convention for
any Laurent polynomial with two-dimensional Newton polygon.

For example, take $C=(2)$ and $\lambda_1=2$. Substitution of
$z_1=Y$ in $F_1$ gives $A=1-Y-2XY^2$. The edge $1-2XY^2$
has root $1/2$ in the coordinate $T=XY^2$. Even with a single
vertex the edge roots depend on the weight.

Write $\langle S\rangle$ for the multiplicative subgroup generated by
$S\subseteq\T$. For fixed weights $\lambda$ and a subgroup $G\subseteq\T$
put
\begin{align*}
 \Roots_\lambda&=\bigcup_{E\text{ edge of }\mathcal P}
       \{\rho\in\T:F_E(\lambda,\rho)=0\},\\
 \Sat(G)&=\{u\in\T:\ u^a\in G\ \text{for some integer }a\geq1\}.
\end{align*}
Thus $\mu_\infty=\Sat(\{1\})$ is the group of roots of unity.
Write $\mathbb S^1=\{u\in\T:|u|=1\}$. Following
\cite[Section~1, p.~3]{BRV}, we call a polynomial \emph{tempered}
if all its edge roots belong to $\mu_\infty$.
The unit-circle convention of~\cite[arXiv version, Definition~1.7
and Proposition~1.8]{GM} requires only membership in $\mathbb S^1$.
Both conventions occur in~\cite[discussion of (3.14)]{N}.
The next theorem distinguishes them for complex weights.

\begin{theorem}[Weight criterion]\label{thm:weights}
For every symmetric integer matrix $C$ and every
$\lambda\in(\T)^m$, the polynomial $A_C(\lambda;X,Y)$ is nonzero
and has the fixed two-dimensional Newton polygon $\mathcal P$. We have
\begin{equation}\label{eq:saturation}
 \Sat\langle\Roots_\lambda\rangle
   =\Sat\langle\lambda_1,\ldots,\lambda_m\rangle .
\end{equation}
In particular,
\begin{align*}
 \Roots_\lambda\subseteq\mu_\infty
     &\quad\Longleftrightarrow\quad \lambda\in\mu_\infty^m,\\
 \Roots_\lambda\subseteq\mathbb S^1
     &\quad\Longleftrightarrow\quad \lambda\in(\mathbb S^1)^m .
\end{align*}
\end{theorem}

An analogous dependence on parameters occurs for knot
super-$A$-polynomials. In the unknot example of Fuji, Gukov and
Su\l kowski~\cite[arXiv version, p.~20]{FGS}, it suffices that the
combination $at^3$ of the parameters $a,t$ be a root of unity.
For the quiver polynomial the edge roots determine the
saturation of the entire group of weights.
This need not identify the weight at each labelled vertex. The
factorization below specifies the signs and bounds the degrees. Let $\Delta_C$ be the largest
absolute value of a square minor of the matrix
\[
  \begin{pmatrix} I_m\\ C\\ C-I_m\\ \one^{\mathsf T}\end{pmatrix},
\]
where $I_m$ is the identity matrix.

\begin{theorem}[Edge factorization]\label{thm:factor}
For every edge $E$ with the convention~\eqref{eq:edge}, there exist
$\sigma_E\in\{1,-1\}$, $\beta_E\in\ZZ^m$ and a nonempty finite list of
pairs $(n_j,d_j)\in\ZZ^m\times\ZZ_{>0}$ indexed by $1\le j\le h_E$,
with repetitions allowed,
such that
\begin{equation}\label{eq:factor}
 F_E(\lambda,T)=\sigma_E\lambda^{\beta_E}
   \prod_{j=1}^{h_E}\bigl(\lambda^{n_j} T^{d_j}-(-1)^{d_jrs}\bigr).
\end{equation}
This identity holds over $\ZZ[\lambda_1^{\pm1},\ldots,\lambda_m^{\pm1}]$.
Writing $n_{j,i}$ for the $i$th coordinate of $n_j$, we have
\[
  \gcd(d_j,n_{j,1},\ldots,n_{j,m})=1,\qquad
  \sum_{i=1}^m n_{j,i}=d_js,\qquad 1\leq d_j\leq\Delta_C.
\]
The vectors $n_j$ taken over all edges span $\QQ^m$.
\end{theorem}

\begin{corollary}\label{cor:principal}
At the unweighted specialization $\lambda=\one$, and more generally
when every $\lambda_i=\pm1$, each edge polynomial is a product of
cyclotomic polynomials up to sign.
\end{corollary}
\begin{proof}
Each factor in~\eqref{eq:factor} becomes $T^{d_j}-1$ or $T^{d_j}+1$
up to sign. Both are products of cyclotomic polynomials.
\end{proof}

Noshchenko obtained results for two vertices and for
$C=\alpha I_m$ with $\alpha\geq2$
\cite[Corollary~5.1 and Theorem~7.1]{N}.
For every symmetric quiver, Corollary~\ref{cor:principal} gives
cyclotomic factorizations at $\lambda=\one$ in the lattice
coordinate~\eqref{eq:edge}. Theorem~\ref{thm:weights} characterizes
the weights in~\cite[(1.6)]{N} for which temperedness holds.
We prove the factorization in Section~\ref{sec:limits} and the
spanning assertion and weight criterion in Section~\ref{sec:reverse}.
There we also extend both theorems to all positive monomial
specializations.

The projection in~\cite[Section~4]{N} presents a difficulty.
On an edge of the universal resultant polytope, the initial form is
a monomial times a power of a binomial
\cite[proof of Proposition~4.2, p.~225]{Sturmfels}. A plane edge can
be the image of a higher-dimensional face, as the connected family in
Section~\ref{sec:connected} illustrates. For general faces, the initial
form factors into resultants attached to cells of a mixed subdivision
\cite[Theorem~4.1]{Sturmfels}, \cite[arXiv version, Theorem~3.12]{DJS}.
To obtain the binomials and signs in~\eqref{eq:factor} after
specialization, we work directly with limits of the equations.

A zero of the resultant need only be a limit of systems
with common roots in the universal coefficient space. We perturb the
coefficients there and prove a multiplicative identity that survives
even when the roots escape the torus. For the converse we work on one
actual solution curve at algebraically independent weights. Orders of
its coordinate functions force the exponent vectors in~\eqref{eq:factor}
to span. The resulting statement about integer vectors then applies to
every specialization with $\lambda\in(\T)^m$.

\subsection{Multiplicity and the coordinate symbol}

The multiplicity of a plane factor controls an integral relation in
its function field. We give this result for monomial specializations.
For $\nu\in\ZZ_{>0}^m$ let $A_\nu$ be the full specialized resultant
for
\begin{equation}\label{eq:monomial}
  Y=z^\nu,\qquad 1-z_i=\epsilon_i\lambda_i X^{\nu_i}z^{C_i}
  \quad(1\le i\le m).
\end{equation}
Here the zeroth support is $\{0,\nu\}$, all other supports are
unchanged, and $A_\one=A$. We impose no primitivity condition on
$\nu$. For an algebraically closed field $k$ of characteristic zero
and $\lambda\in(k^\times)^m$, use the Laurent ring
$k[X^{\pm1},Y^{\pm1}]$. Its units are $cX^aY^b$ with
$c\in k^\times$ and $a,b\in\ZZ$. We identify factors differing by a
unit. Write
\begin{equation}\label{eq:decomp}
 A_\nu=u\prod_{j=1}^l P_j^{e_{P_j}},\qquad
 (A_\nu)_{\red}=\prod_{j=1}^l P_j ,
\end{equation}
where $u$ is a Laurent unit, the $P_j$ are pairwise nonassociate
irreducibles and $e_P\ge1$ denotes the multiplicity of a factor
$P$ of $A_\nu$. The nonvanishing over $k$ follows from the
vertex coefficients in Lemma~\ref{lem:vertices} and
Corollary~\ref{cor:monomial}, since they are signed monomials over
$\ZZ$. For any irreducible Laurent polynomial $P$ over $k$,
write
\[
 K_P=k(P)=\Frac\bigl(k[X^{\pm1},Y^{\pm1}]/(P)\bigr).
\]
We denote the coordinate functions in $K_P$ again by $X,Y$.
By the smooth projective model of $P$ we mean the normalization
of the projective closure of its curve, with function field $K_P$.

We write the Milnor group $K_2^M(F)$ of a field $F$ additively. It is generated by
symbols $\{a,b\}$ with $a,b\in F^\times$, subject to bilinearity in
the multiplicative arguments and the Steinberg relations
$\{a,1-a\}=0$ for $a\ne1$~\cite[Section~1]{Milnor}.
We call $\{X,Y\}\in K_2^M(K_P)$ the coordinate symbol of $P$.
For a torsion element $\eta$ we write $\ord(\eta)$ for the least
positive integer killing it. In particular $\ord(0)=1$.

\begin{theorem}[Integral symbol bound]\label{thm:integral}
For every symmetric integer matrix $C$, every $\nu\in\ZZ_{>0}^m$
and every $\lambda\in(k^\times)^m$ over an algebraically closed
field $k$ of characteristic zero, each irreducible factor $P$
in~\eqref{eq:decomp} admits
$a_1,\ldots,a_m\in K_P^\times$ such that
\begin{equation}\label{eq:transfer}
 e_P\{X,Y\}=-\sum_{i=1}^m\{\lambda_i,a_i\}
 \quad\text{in }K_2^M(K_P),\qquad
 \prod_{i=1}^m a_i^{\nu_i}=Y^{e_P}.
\end{equation}
If all weights are roots of unity, let $N$ be the least positive
integer with $\lambda_i^N=1$ for all $i$. Then
\begin{equation}\label{eq:order}
 N e_P\{X,Y\}=0\quad\text{in }K_2^M(K_P).
\end{equation}
For any positive integers $N,q$ there is an entrywise positive
symmetric $3\times3$ integer matrix with $\nu=\one$ and weights of
least common exponent $N$ for which some factor has multiplicity
$q$ and its symbol has order exactly $Nq$.
\end{theorem}

In particular, at $\lambda=\one$ the symbol vanishes integrally on
every factor of multiplicity one. The proof is in
Sections~\ref{sec:transfer} and~\ref{sec:sharp}. To obtain the integer $e_P$ we
intersect the universal resultant with a two-parameter family of
systems. Orders on the normalization of the resulting curve count
the factor with its full multiplicity.

\subsection{Simultaneous realization by a three-manifold}

Let $\Man$ be a compact connected orientable three-manifold with
$\partial \Man$ a single torus. A marking is an ordered basis
$(\gamma_1,\gamma_2)$ of $\pi_1(\partial \Man)\simeq\ZZ^2$.
Use a base point on the boundary and the same letters for the
images in $\pi_1(\Man)$. Let $\mathcal I_\Man$ consist of the pairs
$(x,y)\in(\T)^2$ for which there are a representation
$\rho:\pi_1(\Man)\to\SL_2(\CC)$ and a vector $v\in\CC^2\setminus\{0\}$
satisfying
\[
 \rho(\gamma_1)v=xv,\qquad \rho(\gamma_2)v=yv .
\]
The boundary eigenvalue variety is the closure
$E(\Man)=\overline{\mathcal I_\Man}$ in $(\T)^2$.
We include reducible representations. If either boundary matrix
has distinct eigenvalues, both are diagonal in its eigenbasis and
the other line gives $(x^{-1},y^{-1})$. Otherwise $x,y\in\{1,-1\}$.
The curve components of $E(\Man)$ together define the squarefree
polynomial $A_\Man$ up to a Laurent unit~\cite[Sections~2.2--2.3]{CCGLS}.
Thus $A_\Man$ is the product of one irreducible equation per
one-dimensional component, with empty product $1$.

\begin{theorem}[Simultaneous realization]\label{thm:top}
For every symmetric integer matrix $C$, $\nu\in\ZZ_{>0}^m$ and
$\lambda\in(\T)^m$, the following conditions are equivalent.
Here $P$ ranges over the irreducible Laurent factors of $A_\nu$ over $\CC$.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item All vertex weights are roots of unity.
\item All edge roots of $A_\nu$ are roots of unity.
\item For every $P$, the symbol $\{X,Y\}$ is torsion in $K_2^M(K_P)$ for $k=\CC$.
\item For every $P$ there is a marked three-manifold $\Man_P$ as above with $P\mid A_{\Man_P}$.
\item There is a single such $\Man$ with
$(A_\nu)_{\red}\mid A_\Man$ in $\CC[X^{\pm1},Y^{\pm1}]$.
\end{enumerate}
\end{theorem}

Write $\Qbar$ for the algebraic closure of $\QQ$ in $\CC$.
For irreducible Laurent polynomials over $\Qbar$, Guilloux and
March\'e~\cite[Proposition~5.2]{GM} characterize individual
three-manifold factors by the torsion of their coordinate symbols.
When the vertex weights are roots of unity, Theorem~\ref{thm:integral}
supplies this torsion in every genus, including on components where
the original Nahm equations have no generic torus solution. Section~\ref{sec:manifolds}
proves Theorem~\ref{thm:top} by combining representations using the
criterion of Liechti and March\'e~\cite[Proposition~2.1]{LM}.
The next results prescribe the boundary basis more precisely.

\subsection{Hyperbolic knots and the choice of meridian}

For an oriented knot $K\subset S^3$ let $N(K)$ be a closed
tubular neighborhood. For the exterior
$\Man_K={S^3\setminus\operatorname{int}N(K)}$, put
$\pi_K=\pi_1(\Man_K)$ with a base point on the boundary.
Mark the exterior
by the positive meridian $\mu$ of linking number one and the
preferred longitude $\ell$, oriented along $K$ with linking number
zero. Denote their eigenvalues on a common eigenline by $M,L$,
respectively. In this marking write $\mathcal I_K$ for the actual
image $\mathcal I_{\Man_K}$ and $A_K(M,L)$ for its
polynomial. In particular $L-1$ is retained, since abelian
representations realize every pair $(M,1)$.
A knot is hyperbolic if its complement admits a complete hyperbolic
metric of finite volume. We call it ribbon if it bounds a smooth
disk in the four-ball on which squared radius is Morse with no
interior local maximum.

For $n\in\ZZ$ use the
torus automorphism $\phi_n:(\T)^2\to(\T)^2$ given by
\begin{equation}\label{eq:shear}
 \phi_n(x,y)=(xy^n,y),\qquad M=XY^n,\quad L=Y.
\end{equation}
Thus $(X,Y)$ are the eigenvalues for $(\mu\ell^{-n},\ell)$,
and $\phi_{-n}$ is the inverse. For any nonzero Laurent polynomial
$B$ over an algebraically closed field $k$ of characteristic zero,
we call $n$ \emph{admissible for $B$} if
$\gcd(B,X^2Y^{2n}-1)=1$ in $k[X^{\pm1},Y^{\pm1}]$.

\begin{theorem}[Hyperbolic knot realization]\label{thm:knot}
For the data of Theorem~\ref{thm:top}, set $B=(A_\nu)_{\red}$
over $\CC$. For each fixed $n\in\ZZ$ the following conditions are
equivalent.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item The weights are roots of unity and $n$ is admissible for $B$.
\item There exists a knot $K\subset S^3$ such that
\begin{equation}\label{eq:knot}
 B(X,Y)\mid A_K(XY^n,Y).
\end{equation}
\item For every $V>0$ there is a hyperbolic ribbon knot $K$ of volume
above $V$ satisfying~\eqref{eq:knot}.
\end{enumerate}
A single such knot works for any prescribed finite list of quiver
data and integers satisfying~{\rm(1)}.
\end{theorem}

Only finitely many $n$ are inadmissible for fixed $B$. They are
precisely those for which $XY^n-1$ or $XY^n+1$ divides $B$.
Each positive integer can occur as the unique exception even for a
connected unweighted quiver (Section~\ref{sec:nolift}).
We allow $A_K$ to have additional factors. The power $e_P$ of a
quiver factor enters the degree bound~\eqref{eq:fieldbound}, whereas
\eqref{eq:knot} concerns the reduced curve.

The proof uses the peripheral realization theorem of Johnson
and Livingston~\cite{JL}. Section~\ref{sec:peripheral} constructs
a finitely generated group in which the prescribed meridian
normally generates and the homological obstruction vanishes.
Silver and Whitten's construction~\cite{SW} then preserves the
required boundary values on a hyperbolic knot. We next determine, for each component, the smallest extension
of its function field over which some knot realizes the prescribed
diagonal boundary matrices.

For a field $F$ and $a\in F^\times$ put $D(a)=\operatorname{diag}(a,a^{-1})$.
A knot realizes $(a,b)\in(F^\times)^2$ diagonally over $F$ if some
$\rho:\pi_K\to\SL_2(F)$ has
$\rho(\mu)=D(a)$ and $\rho(\ell)=D(b)$.

For a normalized discrete valuation $v:F^\times\to\ZZ$ with
residue field $\kappa(v)$, we use the tame symbol
$\partial_v:K_2^M(F)\to\kappa(v)^\times$ given by
\[
 \partial_v\{a,b\}
 =(-1)^{v(a)v(b)}\overline{a^{v(b)}b^{-v(a)}}.
\]
The bar denotes reduction of a unit. This is the convention of
\cite[(10)]{BRV}, inverse to that in \cite[III, Lemma~6.3]{Weibel}.

\begin{theorem}[Smallest field of realization]\label{thm:field}
Let $P$ be an irreducible Laurent polynomial over $k=\Qbar$ or $\CC$.
In $K_2^M(K_P)$ suppose that
$\beta_P=2\{X,Y\}$ has finite order $d_P$.
There is a cyclic extension $L_P/K_P$ of degree $d_P$ with the
following property. For every $n$ admissible for $P$ and every
extension $E/K_P$, some knot realizes $(XY^n,Y)$ diagonally over
$E$ if and only if $L_P$ embeds in $E$ over $K_P$.
For a finite list of such $(P,n)$ one hyperbolic ribbon knot of
arbitrarily large volume realizes the pairs over their respective
$L_P$. At every closed point $v$ of the smooth projective model
of $P$, the ramification index of $L_P/K_P$ at any point above $v$
equals $\ord(\partial_v\beta_P)$.
In particular, for a factor in Theorem~\ref{thm:integral} with weights
of common exponent $N$,
\begin{equation}\label{eq:fieldbound}
 d_P\ \bigm|\ \frac{Ne_P}{\gcd(Ne_P,2)} .
\end{equation}
\end{theorem}

The field $L_P$ is independent of the admissible integer $n$.
It is minimal for matrices with the prescribed diagonal boundary
values. The field generated by traces is a different invariant.
Section~\ref{sec:fields} proves the theorem and exhibits single-vertex
examples with all tame symbols trivial and $d_P$ arbitrarily large.

\subsection{Actual boundary values}

The polynomial $A_K$ records the one-dimensional components of a
closure. To recover the actual image on a prescribed curve, we must
also examine points where the meridian has a repeated eigenvalue.
For any nonzero $B\in\CC[X^{\pm1},Y^{\pm1}]$, put
$V(B)=\{(x,y)\in(\T)^2:B(x,y)=0\}$. For $n\in\ZZ$ define
\begin{equation}\label{eq:holes}
 \mathcal H_n(B)=
 \{(x,y)\in V(B):(xy^n)^2=1,\ y^2\ne1\}.
\end{equation}
A representation $\rho:\pi_K\to\SL_2(\CC)$ has character
$w\mapsto\operatorname{tr}\rho(w)$ on $\pi_K$.
We use the affine $\SL_2(\CC)$ character variety, the quotient
$\operatorname{Hom}(\pi_K,\SL_2(\CC)) /\!/\SL_2(\CC)$ for conjugation,
whose coordinate ring consists of invariant regular functions.

\begin{theorem}[Pointwise realization]\label{thm:actual}
For $C,\nu$ as in Theorem~\ref{thm:top}, let $\lambda\in\mu_\infty^m$
and set $B=(A_\nu)_{\red}$.
For any finite set $S\subset\ZZ$, any integer $r\ge0$ and any $V_0>0$,
there is a hyperbolic ribbon knot $K$ of volume greater than $V_0$
such that for every $n\in S$
\begin{equation}\label{eq:actual}
 V(B)\cap\phi_n^{-1}(\mathcal I_K)
     = V(B)\setminus\mathcal H_n(B).
\end{equation}
For each $n\in S$, no knot realizes a pair in $\phi_n(\mathcal H_n(B))$.
For every $n\in S$ and every $(x,y)$ on the right
of~\eqref{eq:actual}, the character
variety of $K$ contains a closed subvariety isomorphic to
$\mathbb A^r_{\CC}$ whose points are characters of representations
with Zariski-dense image realizing $\phi_n(x,y)$. The same knot can meet these
requirements for any finite list of such data.
\end{theorem}

The equality holds even for inadmissible $n$. For admissible $n$
the omitted set is finite, so the closure recovers every component.
Section~\ref{sec:poles} illustrates this distinction on a line
and relates missing values to closed essential surfaces
(Proposition~\ref{prop:surface}).

For a nonzero Laurent polynomial $B$, write $S_B$ for its support
in $\ZZ^2$. Set
$\mathrm{width}_X(B)=\max_{(a,b)\in S_B}a-\min_{(a,b)\in S_B}a$
and define $\mathrm{width}_Y(B)$ using the second coordinate.

\begin{theorem}[Number of missing values]\label{thm:holes}
For every nonzero squarefree Laurent polynomial $B$ over $\CC$,
counting distinct points gives
\[
 \#\mathcal H_n(B)=2|n|\,\mathrm{width}_X(B)+O_B(1)
 \qquad (|n|\to\infty).
\]
The bounded error is eventually periodic as $n\to+\infty$ and
as $n\to-\infty$.
\end{theorem}

Section~\ref{sec:actual} proves Theorems~\ref{thm:knot}
and~\ref{thm:actual} by specializing representations and treating
the exceptional points separately. Section~\ref{sec:holes} proves
Theorem~\ref{thm:holes}.

\subsection{Prescribing roots at a meridian eigenvalue of either sign}

In the standard marking, $A_K(\epsilon,L)$ is a nonzero Laurent
polynomial for $\epsilon=\pm1$ (Section~\ref{sec:actual}).
Cooper and Long~\cite[Theorem~3.6]{CL} showed that if every
closed incompressible surface in the knot exterior is parallel
to the boundary torus, its only possible nonzero roots are $1$
and $-1$. They divide out the abelian factor $L-1$
in~\cite[p.~752]{CL}. This convention does not affect any
root other than $1$.

\begin{corollary}[A root at $2$]\label{cor:line}
For every $V_0>0$ there is a hyperbolic ribbon knot $K\subset S^3$
of volume greater than $V_0$ such that
\[
 (1-L)^2-M^2\mid A_K(M,L).
 \qquad\text{In particular,}\qquad
 A_K(1,2)=A_K(-1,2)=0 .
\]
\end{corollary}
\begin{proof}
The unweighted one-vertex quiver without loops has polynomial
$1-X-Y$, coprime to $X^2-1$. Theorem~\ref{thm:knot} with $n=0$
gives the factor $1-M-L$. Let $\alpha:\pi_K\to\ZZ$ be the
abelianization with $\alpha(\mu)=1$ and $\alpha(\ell)=0$.
Twisting a representation $\rho$ by
$g\mapsto(-1)^{\alpha(g)}\rho(g)$ sends $(M,L)$ to $(-M,L)$.
This involution preserves the boundary image and its closure,
so $1+M-L$ is a second, relatively prime factor.
\end{proof}

This answers Question~4.7 of Cooper and Long~\cite[authors'
version, p.~6]{CL96}.
In their variable order $(L,M)$, the point $(2,1)$ violates
the conclusion of their Corollary~4.5 without the surface hypothesis. It also satisfies
$L^qM^p=1$ for $(p,q)=(1,0)$, yet filling along
$\ell^q\mu^p=\mu$ gives $S^3$, whose fundamental group is cyclic.
Thus neither Proposition~4.4 nor Corollary~4.5 of~\cite{CL96}
extends to all knots. Counting curve factors with repetitions,
as in~\cite[Section~2]{CL96}, leaves the obstruction unchanged.
Cooper and Long already noted before their Corollary~4.5
a gap in the argument in~\cite[Section~2.8]{CCGLS}.
Boden~\cite[arXiv version, p.~3, after (1)]{Boden} reported
exceptions to a normalization that also requires the scalar
coefficient to be a sign. The root $2$ persists under multiplication
by any Laurent unit over $\CC$.

Berest and Samuelson~\cite[Remark~8.12]{BS} suggested that the
surface hypothesis in~\cite[Theorem~3.6]{CL} might be unnecessary.
For the knots of Corollary~\ref{cor:line}, evaluation at $(1,2)$ gives
\[
 (L-L^{-1})^j\notin (A_K(M,L),M-M^{-1})
 \quad\text{in }\CC[M^{\pm1},L^{\pm1}]
 \quad(j\ge1).
\]
Indeed the left side evaluates to $(3/2)^j$ and both generators
vanish. In particular $A_K(1,L)$ cannot divide any power of $L^2-1$. This rules out the proposed extension. It does not decide
their weak Brumfiel--Hilden conjecture~\cite[Conjecture~8.5]{BS},
which asks for equality of two ideals.

In fact the nonzero roots that can occur are exactly the nonzero
algebraic numbers. We can prescribe a lower bound on the number of branches at each root.
By a graph through $(x,y)$ we mean a local analytic branch
$Y=g(X)$ with $g(x)=y$. Such a graph is smooth and transverse
to $X=x$. Its slope is $g'(x)$.

\begin{theorem}[Meridional specialization]\label{thm:prescribe}
Let $s\ge1$, let $c_1,\ldots,c_s\in\Qbar^\times$ be distinct,
and let $m_1,\ldots,m_s$ be positive integers. For every $V_0>0$
there is a hyperbolic ribbon knot $K\subset S^3$ of volume greater
than $V_0$ such that for both $\epsilon=1$ and $\epsilon=-1$,
\begin{equation}\label{eq:special}
 0\ne A_K(\epsilon,L),\qquad
 \prod_{i=1}^s(L-c_i)^{m_i}\mid A_K(\epsilon,L).
\end{equation}
At each $(\epsilon,c_i)$ the curve of $A_K$ has at least $m_i$
graphs with pairwise distinct slopes.

One can choose a single unweighted symmetric quiver $C$ with
strictly positive entries and even diagonal such that, writing
$B_C=(A_C(\one;X,Y))_{\red}$, one has
\begin{equation}\label{eq:whole}
 B_C(M,L)\mid A_K(M,L),\qquad
 0\ne B_C(1,Y),\qquad
 \prod_{i=1}^s(Y-c_i)^{m_i}\mid B_C(1,Y).
\end{equation}
The $m_i$ graphs at $(1,c_i)$ can be taken on $B_C=0$.
Every torus point of this curve has a torus lift, and for every
fixed $X\in\T$ the vertex equations in~\eqref{eq:system} have
only finitely many torus solutions.
\end{theorem}

The multiplicities in~\eqref{eq:special} are lower bounds.
Each root occurs with the same multiplicity as its algebraic
conjugates and its inverse. Indeed simultaneous inversion preserves
the boundary image and its closure. A finite presentation of $\pi_K$ gives polynomial relations on the
generator matrices. The two eigenvector equations and the
condition that the vector be nonzero are also defined over $\QQ$.
Eliminating the matrix and vector variables shows that the
closure is defined over $\QQ$. Its curve components are defined
over $\Qbar$ and are permuted by Galois conjugation.
As no line $M=\pm1$ is a component, every nonzero root of the
specialization is algebraic. Thus for either sign and any $V_0>0$,
\[
 \bigcup_{\substack{K\ \mathrm{hyperbolic\ ribbon}\\
       \mathrm{vol}(S^3\setminus K)>V_0}}
   \{c\in\T:A_K(\epsilon,c)=0\}=\Qbar^\times .
\]
Removing the abelian factor preserves this assertion and
\eqref{eq:special} if one first requests one extra branch at $1$
when it is prescribed. For $c_i^2\ne1$ none of the points
$(\epsilon,c_i)$ comes from an actual representation.
Proposition~\ref{prop:surface} gives a divergent trace along
each branch approaching such a point.

Section~\ref{sec:prescribe} proves Theorem~\ref{thm:prescribe}.
We encode a polynomial equation by products of coordinates
paired as $u,1-u$. A parameter in the matrix separates the slopes.
The main global issue is to exclude vertical components $X=X_0$
even in the full resultant. A cyclic ordering of the additions
allows us to rule out both roots escaping the torus and curves
of genuine solutions at fixed $X_0$.

\subsection{A regular longitude coefficient}

The point $(1,2)$ in Corollary~\ref{cor:line} distinguishes two
rings in which one can ask for divisibility. On the boundary curve
the quotient $(L-L^{-1})/(M-M^{-1})$ has a pole at this point.
On the character variety the same quotient, wherever defined,
comes from a single regular function. We prove this by determining
a centralizer in the Brumfiel--Hilden algebra.

For a finitely generated group $\Gamma$ put
\[
 H=H[\Gamma]=\CC[\Gamma]\big/
 \big\langle g(h+h^{-1})-(h+h^{-1})g:g,h\in\Gamma\big\rangle,
\]
where the ideal is two-sided. Write $g$ also for its image in $H$
and set $t_g=g+g^{-1}$. In this discussion $R$ denotes the trace
algebra $H^+[\Gamma]=\CC[t_g:g\in\Gamma]\subset H$.
It is central by construction. These are the conventions
of Brumfiel and Hilden~\cite{BH} and
Berest and Samuelson~\cite[(3.3)]{BS}.
For every representation $\rho:\Gamma\to\SL_2(\CC)$ the map
$g\mapsto\rho(g)$ factors through $H$, with $t_g$ acting by the
scalar $\operatorname{tr}\rho(g)$. We use the same notation for
the resulting trace functions. We retain the full trace algebra
before passing to the reduced character variety. In particular,
the affine character scheme has coordinate ring $R$
by~\cite[Proposition~9.1]{BH}, \cite[Theorem~3.2(1)]{BS}.

\begin{theorem}[Centralizer of a normal generator]\label{thm:centralizer}
Let $\Gamma$ be a finitely generated group and $\mu\in\Gamma$
with $\Gamma=\langle g\mu g^{-1}:g\in\Gamma\rangle$. Let $\mx$ be the image of $\mu$
in $H$ and $u=\mx-\mx^{-1}$. Then
\[
 \{h\in H:h\mx=\mx h\}=R[\mx^{\pm1}]=R+Ru .
\]
If the abelianization $\Gamma/[\Gamma,\Gamma]$ is infinite cyclic, the map
$R^2\to R+Ru$, $(a,b)\mapsto a+bu$, is an isomorphism of
$R$-modules.

In particular, for every knot $K\subset S^3$, take
$\Gamma=\pi_K$ and let $\my$ be the image of $\ell$.
There is a unique $b_K\in R$ such that
\begin{equation}\label{eq:bh}
 \my-\my^{-1}=b_K(\mx-\mx^{-1}).
\end{equation}
In $R$ one has
\begin{equation}\label{eq:quotient}
 t_\ell^2-4=(t_\mu^2-4)b_K^2 .
\end{equation}
\end{theorem}

The inclusion $\my\in R[\mx^{\pm1}]$ is the peripheral
Brumfiel--Hilden conjecture in the form
of~\cite[Conjectures~1.3 and~3.4]{BS}. Berest and Samuelson
proved it for torus knots, two-bridge knots and certain pretzel
knots, and gave results for connected sums
and peripheral epimorphisms~\cite[Theorem~1.5 and Lemma~4.2]{BS}. Gallagher~\cite[Theorem~23]{Gallagher}
verified the condition for the pretzel knots $P(3,5,7)$ and $P(3,5,9)$. The argument in
Section~\ref{sec:bh} works directly in $H$, so it also applies
when the trace algebra has nilpotents.

The distinction from the weak Brumfiel--Hilden conjecture
in~\cite[Conjecture~8.5]{BS} is important. In our variables,
let $J_K$ be the kernel of the homomorphism
$\CC[M^{\pm1},L^{\pm1}]\to H$ sending $(M,L)$ to $(\mx,\my)$.
That conjecture compares $(J_K,M-M^{-1})$ with
$(A_K,M-M^{-1})$ in the boundary Laurent ring.
Equation~\eqref{eq:bh} allows a coefficient in the full trace
algebra. Proposition~\ref{prop:surface} computes the pole order of
the induced rational function on branches of the boundary curve.
In particular, the knots of Corollary~\ref{cor:line} satisfy
\eqref{eq:bh} even though no Laurent polynomial in $M,L$ can
supply this coefficient on the entire boundary image.

\subsection{The deformed peripheral map}

The same coefficient removes the apparent poles in the
two-parameter deformation of the restriction map studied
in~\cite{BS}. We give the coordinates to fix the signs.
Here $t_1,t_2\in\T$ denote deformation parameters.
Put $r=t_1-t_1^{-1}$, $s=t_2-t_2^{-1}$,
and denote by $\mathcal X_{r,s}$ the affine cubic
\begin{equation}\label{eq:affcubic}
 x^2+y^2+z^2+xyz+rsx=4+r^2+s^2 .
\end{equation}
We use the specialization $q=-1$, $t_3=t_4=1$
of~\cite[Theorem~2.7]{BS}. The boundary character scheme is
$\mathcal X_{0,0}$, with coordinates $x_0,y_0,z_0$ pulling back
to $-t_\mu,-t_\ell,-t_{\mu\ell}$ under restriction.
Here the three loops have slopes $(1,0),(0,1),(1,1)$ in the
basis $(\mu,\ell)$ and each loop represents the negative of its
trace~\cite[Theorem~2.3 and Corollary~2.14]{BS}.
The rational map $\mathcal X_{0,0}\dashrightarrow\mathcal X_{r,s}$
induced by the Dunkl embedding is given on $x_0^2\ne4$ by the following formulas~\cite[Corollary~2.16]{BS}.
\begin{equation}\label{eq:dunkl}
 \begin{aligned}
 x&=x_0,\\
 y&=t_2y_0+\frac{-s(x_0^2y_0+x_0z_0-2y_0)+r(2z_0+x_0y_0)}{x_0^2-4},\\
 z&=t_2z_0+\frac{s(2z_0+x_0y_0)-r(x_0z_0+2y_0)}{x_0^2-4}.
 \end{aligned}
\end{equation}

\begin{theorem}[Regular deformation]\label{thm:cubic}
For every knot $K\subset S^3$, the composite of boundary
restriction with~\eqref{eq:dunkl} extends to a morphism from
$\operatorname{Spec}H^+[\pi_K]$ to $\mathcal X_{r,s}$, regular
also in $(t_1,t_2)\in(\T)^2$. Put
$T=t_\mu$, $D=T^2-4$, $a=t_\ell/2$ and $b=b_K/2$.
An extension is given by
\begin{equation}\label{eq:deformed}
 \begin{aligned}
 x&=-T,\\
 y&=-2t_2a+s(a-Tb)-2rb,\\
 z&=-t_2(Ta+Db)-2sb-r(a+Tb).
 \end{aligned}
\end{equation}
For $t_1=t_2=1$ it is the ordinary restriction map.
\end{theorem}

This proves the regular extension asserted in
\cite[Conjecture~1.2]{BS}. In Section~\ref{sec:cubic} we make
the cancellation before specializing to the trace algebra.
This avoids a nonzero-divisor hypothesis on $D$ in that algebra.
We make no assertion for general $q$.
For the knots in Proposition~\ref{prop:surface}, the corresponding
map on the boundary eigenvalue curve extends to its normalization
only when $t_1,t_2\in\{1,-1\}$ (Corollary~\ref{cor:boundarycubic}).

\section{The Nahm equations and the resultant}\label{sec:nahm}

\subsection{The distinguished branch}

Panfil and Su\l kowski~\cite[(3.41)--(3.43)]{PS} obtain the Nahm
equations and the product coordinate from the classical limit of the
motivic Donaldson--Thomas series. We derive the branch through
$X=0$, $z=\one$ directly from the shift ratios. The parameters
$b_i$ and the product coordinate $Z$ in~\cite[(1.37)]{Xing}
correspond to $\epsilon_i\lambda_i$ and $Y$, respectively.

Let $q^{1/2}$ be an indeterminate, $q=(q^{1/2})^2$, and put
for $k\ge0$
$(q;q)_k=\prod_{a=1}^k(1-q^a)$, with $(q;q)_0=1$. For independent
variables $x=(x_1,\ldots,x_m)$ use the series
\begin{equation}\label{eq:DT}
 P_C(x;q)=\sum_{d\in\ZZ_{\geq0}^m}
 \frac{(-q^{1/2})^{d^{\mathsf T}Cd}}{\prod_i(q;q)_{d_i}}x^d
 \in\QQ(q^{1/2})[[x_1,\ldots,x_m]].
\end{equation}
For entrywise nonnegative $C$ this is the motivic quiver series in
\cite[(2.1)]{LNPS}. Let $L_i$ replace $x_i$ by $qx_i$ and fix the
other variables. These commuting automorphisms of the series ring
define $L^a=\prod_i L_i^{a_i}$ for $a\in\ZZ^m$. Put
$R_a=(L^aP_C)/P_C$, which exists since $P_C(0;q)=1$.

\begin{proposition}\label{prop:ratios}
For every $a\in\ZZ^m$, each coefficient of $R_a$ is regular at $q^{1/2}=1$.
The resulting series is $z^a$, where the series $z_i$ are the unique
solutions with constant term one of
\[
  1-z_i=\epsilon_i x_i z^{C_i}.
\]
After $x_i=\lambda_i X$, the specialization of $R_\one$ at
$q^{1/2}=1$ gives the coordinate $Y$ of~\eqref{eq:system}
for the shift in~\cite[(2.17)]{LNPS}. The resulting solution germ
in $(X,Y,z)$ is smooth with parameter $X$ and satisfies
\begin{equation}\label{eq:germ}
 z_i=1-\epsilon_i\lambda_i X+O(X^2),\qquad
 Y=1-\Bigl(\sum_i\epsilon_i\lambda_i\Bigr)X+O(X^2).
\end{equation}
\end{proposition}

\begin{proof}
Write $p_d$ for the coefficient of $x^d$ in~\eqref{eq:DT}.
Symmetry gives $(d+e_i)^{\mathsf T}C(d+e_i)-d^{\mathsf T}Cd
=2(Cd)_i+C_{ii}$. Hence
\[
 (1-q^{d_i+1})p_{d+e_i}
    =\epsilon_i q^{C_{ii}/2} q^{(Cd)_i}p_d .
\]
Multiply by $x^{d+e_i}$ and sum over $d$. Terms with exponent zero
in $x_i$ cancel in $P_C-L_iP_C$. Division by $P_C$ now gives
the shift equations of~\cite[(2.16)]{LNPS},
\begin{equation}\label{eq:shift}
  1-R_{e_i}=\epsilon_i q^{C_{ii}/2} x_i R_{C_i}.
\end{equation}
For all $a,b\in\ZZ^m$ one has
$R_{a+b}=R_a L^a(R_b)$ and $R_{-e_i}=1/L_i^{-1}(R_{e_i})$.
Thus regularity through any total degree for the $R_{e_i}$ implies
regularity through that degree for every $R_a$. Indeed, shifts only
multiply coefficients by powers of $q$, and the series being inverted
have constant term one. Degree zero starts the induction. The factor
$x_i$ in~\eqref{eq:shift} advances it by one degree.

At $q^{1/2}=1$ the shifts act trivially on regular coefficients, so
$R_a$ specializes to $z^a$ with $z_i=R_{e_i}|_{q^{1/2}=1}$.
Equation~\eqref{eq:shift} now gives the asserted equations and
determines every positive degree from lower ones. After the one-variable
substitution the Jacobian of $(F_i)_{i=1}^m$ in $z$ at $(0,\one)$
is $-I_m$. The implicit function theorem gives the analytic germ.
Differentiating at zero and multiplying the coordinates yields
\eqref{eq:germ}.
\end{proof}

\subsection{Symbols of the limiting equations}

The following cancellation applies both to actual lifts of
\eqref{eq:monomial} and to the leading terms of lifts that leave
the torus. It is related to Nahm's observation for symmetric matrices
recalled in~\cite[Section~7.1(i), p.~417]{CGZ}.

\begin{lemma}\label{lem:symbol}
Let $C\in\ZZ^{m\times m}$ be symmetric, $F$ a field of
characteristic zero, $\nu\in\ZZ_{>0}^m$ and
$X,Y,\lambda_i,\xi_i\in F^\times$. Suppose $\xi^\nu=Y$ and put
$H_i=\epsilon_i\lambda_i X^{\nu_i}\xi^{C_i}$. If for each $i$ at
least one of the following relations holds,
\begin{equation}\label{eq:four}
 \xi_i=1,\qquad H_i=1,\qquad H_i=-\xi_i,\qquad H_i=1-\xi_i,
\end{equation}
then in $K_2^M(F)$ we have
\begin{equation}\label{eq:symbol}
  \{X,Y\}=-\sum_i\{\lambda_i,\xi_i\}.
\end{equation}
\end{lemma}

\begin{proof}
For $a\ne0,1$ the Steinberg relations for $a$ and $a^{-1}$ give
$\{a,(1-a)/(1-a^{-1})\}=\{a,-a\}=0$. This also holds for $a=1$.
Expanding $\{ab,-ab\}=0$ gives
$\{a,b\}=-\{b,a\}$
\cite[Lemma~1.1 and its proof]{Milnor}. Thus $\{H_i,\xi_i\}=0$
in all four cases of~\eqref{eq:four}. By bilinearity,
\[
 0=\sum_i\{H_i,\xi_i\}
  =\{X,\xi^\nu\}+\sum_i\{\lambda_i,\xi_i\}
    +\sum_i C_{ii}\{-1,\xi_i\}
    +\sum_{i,j}C_{ij}\{\xi_j,\xi_i\}.
\]
Since $C$ is symmetric, the off-diagonal terms cancel in pairs.
The contribution from each diagonal entry is
$C_{ii}\{-\xi_i,\xi_i\}=0$.
\end{proof}

An actual solution satisfies the last relation in every row. At
$\lambda=\one$ this gives vanishing in the field of a lift. The
function field of a plane component need not contain the lift, and
some components have no lift at their generic point
(Section~\ref{sec:nolift}). Section~\ref{sec:transfer} explains how
to descend the relation with the correct multiplicity.

\subsection{Approximation in coefficient space}

\begin{lemma}\label{lem:incidence}
For $S_0=\{0,\one\}$ or more generally $S_0=\{0,\nu\}$, with
$\nu\in\ZZ_{>0}^m$, take $S_i=\{0,e_i,C_i\}$ for $1\le i\le m$.
In the affine space of coefficient tuples for these supports, the
Zariski closure of systems with a common torus root is an irreducible
hypersurface defined over $\QQ$. Each point of this hypersurface is a
limit, in the usual complex topology, of systems with a common torus
root.
\end{lemma}
\begin{proof}
Write $c=(c_{i,a})_{0\le i\le m,\ a\in S_i}$ and
$D=\sum_{i=0}^m |S_i|$. The incidence variety is
\[
 \mathcal Z=\{(c,z)\in\CC^D\times(\T)^m:
       f_i(c,z)=0\ (0\le i\le m)\},\qquad
 f_i(c,z)=\sum_{a\in S_i}c_{i,a}z^a .
\]
Solving for each $c_{i,0}$ identifies $\mathcal Z$ with
$(\T)^m\times\CC^{D-m-1}$. The closure of its image under
$(c,z)\mapsto c$ is irreducible of dimension at most $D-1$.
At $z=\one$, take $f_0=1-z^\nu$ and $f_i=1-z_i$ for $i>0$.
A tangent vector in the kernel of the projection must have zero
$z$-component by the last $m$ equations. The differential thus has rank
$D-1$, proving equality of dimensions. The parametrization has rational
coefficients, so its ideal of relations is defined over $\QQ$
(equivalently, compute its kernel by substitution degree by degree).
This gives the primitive equation used in~\eqref{eq:A}.

The image is constructible by Chevalley's theorem. Its complex
topological closure equals its Zariski closure
\cite[Theorem~9.7 and Aside~9.8]{Milne}. In particular the approximation
can be made with arbitrarily small errors in every coefficient.
\end{proof}

\section{From limits of systems to edge factors}\label{sec:limits}

\subsection{A finite list of leading equations}

Along a sequence of common roots, the coordinates may approach zero or
infinity at unrelated rates. We will only need to know which terms in
each row remain comparable to the largest one. For sequences of
nonzero complex numbers, the notation $u_k\sim v_k$ means
$u_k/v_k\to1$.

\begin{lemma}\label{lem:limit}
Fix $(r,s)\in\ZZ^2$. There is a list of at most $4^m$ pairs
$(n,d)\in\ZZ^m\times\ZZ_{>0}$ depending only on $C,r,s$, each
satisfying
\begin{equation}\label{eq:pair}
 \gcd(n_1,\ldots,n_m,d)=1,\qquad \sum_i n_i=ds,\qquad d\leq\Delta_C,
\end{equation}
with the following property. Let $t_k>0$ tend to zero and let
$(\lambda^{(k)},X_k,Y_k)\in(\T)^{m+2}$ be zeros of $A$ such that
\begin{equation}\label{eq:scale}
  \lambda^{(k)}\longrightarrow\lambda\in(\T)^m,\qquad
  X_k\sim X_0t_k^r,\qquad Y_k\sim Y_0t_k^s,\qquad X_0Y_0\ne0.
\end{equation}
Then at least one pair in the list satisfies
\begin{equation}\label{eq:consequence}
 \lambda^n (X_0^sY_0^{-r})^d=(-1)^{drs}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Approximate roots.}
We may assume $t_k<1$. By Lemma~\ref{lem:incidence} we can perturb the universal
coefficients at the $k$th system by less than
\[
  k^{-1}\min\bigl(1,|Y_k|,\min_i|\lambda_i^{(k)}X_k|\bigr)
\]
in each entry and obtain a common torus root $z=z^{(k)}$. At a
coincident exponent, assign the entire error to the term whose
original coefficient was $1$ or $-1$. Put
$H_i=\epsilon_i\lambda_i^{(k)}X_k z^{C_i}$ and
$D_i=\max(1,|z_i|,|H_i|)$. The first row has perturbed coefficients
$Y_k(1+O(k^{-1}))$ and $-1+O(k^{-1})$. In row $i$ the absolute error
in the equation is at most $(1+|z_i|+|H_i|)/k$. Consequently
\begin{equation}\label{eq:approx}
 \frac{z^\one}{Y_k}\longrightarrow1,\qquad
 \frac{1-z_i-H_i}{D_i}\longrightarrow0.
\end{equation}

\emph{A rational linear system.}
Pass to a common subsequence along which all triples
$(1,z_i,H_i)/D_i$ converge. The largest absolute value in each triple
is one. By~\eqref{eq:approx} at least two entries have nonzero limit.
Set
\[
 v_i^{(k)}=\frac{\log|z_i|}{\log t_k},\qquad
 b_i(v)=r+(Cv)_i\quad(v\in\mathbb R^m).
\]
The first column lists the entries with nonzero normalized
limits. Dividing the approximate equation by one such entry gives
the second column. The last column records the corresponding
equalities of orders.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Surviving terms & Consequence & Equations for $v$\\
\midrule
$1,z_i$ & $z_i\to1$ & $v_i=0$\\
$1,H_i$ & $H_i\to1$ & $b_i(v)=0$\\
$z_i,H_i$ & $H_i/z_i\to-1$ & $b_i(v)=v_i$\\
$1,z_i,H_i$ & $z_i,H_i$ have limits in $\T$ & $v_i=b_i(v)=0$\\
\bottomrule
\end{tabular}
\end{center}
Every equation in the last column holds up to $o(1)$ at $v^{(k)}$,
since $\log|H_i|/\log t_k=b_i(v^{(k)})+o(1)$.
Also $\sum_i v_i^{(k)}=s+o(1)$ by the product equation.

For each of the at most $4^m$ choices of rows, impose the indicated
equations together with $\sum_i v_i=s$. The system for the observed
choice is consistent. Indeed, writing it as $Bv=c$, we have
$Bv^{(k)}\to c$, and the image of $B$ is closed. This argument allows
unbounded $v^{(k)}$. For each consistent choice, fix one nonsingular
minor of order $\operatorname{rank} B$, set the other variables to
zero, and solve the independent equations. All rows of $B$ occur in
the matrix defining $\Delta_C$. Cramer's rule gives a solution $n/d$
whose least positive common denominator $d$ divides the absolute value
of the chosen minor. Minimality gives $\gcd(n_1,\ldots,n_m,d)=1$, and the last
equation gives $\sum_i n_i=ds$. This constructs the list
in~\eqref{eq:pair}.
We use only the equalities in the table, so the selected rational
solution need not realize any prescribed inequalities of orders.

\emph{Multiplication of the leading terms.}
Take the pair selected for the observed rows and put
$M_i=dr+(Cn)_i$. In the four cases in the table we have, respectively,
$n_i=0$, $M_i=0$, $M_i=n_i$, and $M_i=n_i=0$. In every case
\begin{equation}\label{eq:rowlimit}
 (-1)^{M_i n_i} H_i^{n_i}z_i^{-M_i}\longrightarrow 1 .
\end{equation}
In the third case the sign is $(-1)^{n_i^2+n_i}=1$ after taking
the limit. Multiplying the left sides of~\eqref{eq:rowlimit} gives
\[
 (-1)^{d^2rs+n^{\mathsf T}Cn+\sum_i C_{ii}n_i}
 (\lambda^{(k)})^n X_k^{ds}(z^\one)^{-dr}
 z^{(C^{\mathsf T}-C)n}.
\]
Symmetry removes the last monomial and gives
$n^{\mathsf T}Cn\equiv\sum_i C_{ii}n_i\pmod2$. Now use
\eqref{eq:approx} and~\eqref{eq:scale}. The powers of $t_k$ cancel,
and $d^2rs\equiv drs\pmod2$, which proves~\eqref{eq:consequence}.
\end{proof}

The use of the least denominator before multiplication fixes the sign
in~\eqref{eq:consequence}. Extracting roots from an identity for a
nonprimitive pair would introduce an ambiguity by a root of unity.

\subsection{Nonvanishing and factorization}

\begin{proposition}\label{prop:factor}
For each $\lambda\in(\T)^m$, $A_C(\lambda;X,Y)$ is nonzero with
two-dimensional Newton polygon $\mathcal P$. For each edge, the factorization
\eqref{eq:factor} holds with $\sigma_E$ provisionally in $\T$ and
with all pairs satisfying~\eqref{eq:pair}.
\end{proposition}
\begin{proof}
If $A$ vanished identically for a fixed $\lambda$, we could use
$X_k=t_k$ and $Y_k=Y_0$ for arbitrary $Y_0\in\T$. For $(r,s)=(1,0)$,
Lemma~\ref{lem:limit} requires $Y_0^d=\lambda^n$ for one of finitely
many pairs, a contradiction.

Choose complex weights algebraically independent over $\QQ$. The
support in $X,Y$ is then the symbolic support. The germ
\eqref{eq:germ} lies on $A=0$, and $Y'(0)\ne0$. A single monomial
cannot vanish there for small $X\ne0$. If the support were collinear,
factoring out a monomial would give a nonzero univariate polynomial
in $X^aY^b$ for some $(a,b)\ne(0,0)$. On the punctured germ this
monomial would be constant and nonzero. Its order at zero gives $a=0$,
and $Y'(0)\ne0$ then gives $b=0$. Thus $\mathcal P$ is two-dimensional.

Fix an edge $E$ and let $h=\min_{(a,b)\in \mathcal P}(ra+sb)$. Consider
\[
 G(t,\lambda,u,v)=t^{-h}A(\lambda;t^r u,t^s v).
\]
This is polynomial in $t$, with
$G(0,\lambda,u,v)=u^{a_E}v^{b_E} F_E(\lambda,u^s v^{-r})$.
For any zero $(\lambda,T)$ of $F_E$ in $(\T)^{m+1}$ choose
$u,v\in\T$ with $u^s v^{-r}=T$. Such a choice exists by
$\gcd(|r|,|s|)=1$. Through $(\lambda,u,v)$ choose a complex affine
line on which $G(0,\cdot)$ is not identically zero. This can be done
by joining the point to one where the initial form is nonzero.
Take a sequence of disks in this line shrinking to the chosen
point, all inside the torus, with no boundary zeros of $G(0,\cdot)$.
Choose $0<t_k<1/k$ so that on the $k$th boundary
$|G(t_k,\cdot)-G(0,\cdot)|<|G(0,\cdot)|$.
By Rouch\'e's theorem $G(t_k,\cdot)$ has a zero
$(\lambda^{(k)},u_k,v_k)$ in the disk. Thus $X_k=t_k^r u_k$ and
$Y_k=t_k^s v_k$ give~\eqref{eq:scale} with $(X_0,Y_0)=(u,v)$. This construction
works at multiple roots and allows the weights to vary.

By Lemma~\ref{lem:limit}, every torus zero of $F_E$ is a zero of the
product over the finite list of
\[
 B_{n,d}=\lambda^n T^d-(-1)^{drs}.
\]
In the Laurent polynomial ring
$\CC[\lambda_1^{\pm1},\ldots,\lambda_m^{\pm1},T^{\pm1}]$, each
$B_{n,d}$ is irreducible. Indeed the primitive vector $(n,d)$ extends
to a basis of $\ZZ^{m+1}$, so a monomial change of coordinates makes
$B_{n,d}$ a variable minus a nonzero constant. The Nullstellensatz
on the torus puts the product in the radical of $(F_E)$.
Thus every irreducible divisor of $F_E$ divides at least one
$B_{n,d}$. The two endpoint terms ensure that $F_E$ is not a unit.
Factoring $F_E$ itself, repeating each divisor according to its
multiplicity, gives~\eqref{eq:factor} up to a Laurent unit.
The minimum $T$-degree of both $F_E$ and the binomial product is zero,
so the unit has the form $\sigma_E\lambda^{\beta_E}$.

Both endpoint coefficients are therefore nonzero scalar multiples of
weight monomials. Every vertex survives at every $\lambda\in(\T)^m$,
proving the assertion about $\mathcal P$.
\end{proof}

\subsection{The scalar at an endpoint}

\begin{lemma}\label{lem:vertices}
Each vertex coefficient of $A$ is a weight monomial with coefficient
$1$ or $-1$. Consequently $\sigma_E=\pm1$ in Proposition~\ref{prop:factor}.
\end{lemma}
\begin{proof}
Sturmfels's vertex coefficient theorem
\cite[Corollary~3.1, p.~219]{Sturmfels} gives coefficients $\pm1$
at the vertices of the Newton polytope of the primitive universal
resultant $R$. Here the differences in the supports generate $\ZZ^m$,
since they include every $e_i$. The family is essential. In a proper
subfamily, the vectors $e_i$ from its positive-index rows, together
with $\one$ if row zero occurs, are linearly independent. Thus the
sum of the corresponding convex hulls has dimension at least the
size of the subfamily, while the full sum has dimension $m$.
Under these two hypotheses the sparse eliminant and the sparse
resultant in the terminology of D'Andrea and Sombra agree up to
sign~\cite[arXiv version, Proposition~3.10]{DS}.

Write the universal rows with separate coefficient variables as
\[
  a_0+a_1z^\one,\qquad A_i+B_i z_i+D_i z^{C_i}.
\]
Let $\widetilde R$ be $R$ with sums of these variables substituted
at repeated exponents. The vertex assertion persists for
$\widetilde R$. Indeed, choose a generic linear functional exposing a
given vertex of the expanded support. In each sum, its larger-weight
variable must receive the entire power to maximize the functional.
The corresponding multinomial coefficient is one, and merging the
variables recovers a unique monomial of $R$. The induced functional
on the original variables exposes that monomial as a vertex of $R$.

We must also check the projection to $X,Y$. Row scalings and the
rescalings $z_j\mapsto t_j z_j$ for $t_j\in\T$ preserve the universal
hypersurface. Irreducibility makes $R$ homogeneous for each of these
actions, since the transformed equation is a scalar multiple of $R$.
These homogeneities persist after splitting coefficients. Denote the
row degrees by $h_0,\ldots,h_m$ and the weights for the variable
rescalings by $\gamma_1,\ldots,\gamma_m$. In any monomial of
$\widetilde R$, put $k=\deg a_0$, $p_i=\deg D_i$. All other exponents
are determined by
\begin{align*}
 \deg a_1&=h_0-k,\\
 \deg B_j&=\gamma_j-(h_0-k)-\sum_i C_{ij}p_i,\qquad
 \deg A_j=h_j-p_j-\deg B_j .
\end{align*}
The substitution~\eqref{eq:system} sends this monomial, up to sign,
to $\lambda^p X^{\sum_i p_i} Y^k$. Distinct monomials have distinct
images when the weights are retained, so there is no cancellation.

By Proposition~\ref{prop:factor}, a vertex in the $X,Y$-plane has
just one weight monomial in its coefficient. It has just one preimage
in the support of $\widetilde R$. A functional exposing the projected
vertex therefore exposes that preimage, whose coefficient is $\pm1$.
Taking the constant term in $T$ in the factorization gives the claim
about $\sigma_E$.
\end{proof}

\section{Recovering the vertex weights}\label{sec:reverse}

We now prove that the edge exponent vectors span $\QQ^m$.
The essential point is to compute orders on a curve where every
$z_i$ is a rational function. Throughout the next proof the weights
are complex numbers algebraically independent over $\QQ$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:factor}]
Proposition~\ref{prop:factor} and Lemma~\ref{lem:vertices} leave only
the spanning assertion. Let $D$ be the smooth projective model of the
irreducible component of~\eqref{eq:system} containing the germ
\eqref{eq:germ}, with all the coordinates $z_i$ retained. There is a
unique such component, of dimension one, by the Jacobian computation
in Proposition~\ref{prop:ratios}. Equivalently, take its projective
closure and normalize. The functions $X,Y,z_i$ on $D$ are nonzero
as rational functions.

At a point $P_0\in D$, let
\[
 U=\ord_{P_0}X,\qquad V=\ord_{P_0}Y,\qquad k_i=\ord_{P_0}z_i .
\]
We take orders positive at zeros and negative at poles. Choose
a uniformizer $\pi$ and put $k=(k_i)_{i=1}^m$,
$X_0=(\pi^{-U}X)(P_0)$ and $Y_0=(\pi^{-V}Y)(P_0)$.
Apply the tame symbol at $P_0$ to~\eqref{eq:symbol} with $\xi_i=z_i$.
Since the $\lambda_i$ are constants, we obtain
\[
 \partial_{P_0}\{X,Y\}=(-1)^{UV}X_0^VY_0^{-U},\qquad
 \partial_{P_0}\{\lambda_i,z_i\}=\lambda_i^{k_i}.
\]
Consequently
\begin{equation}\label{eq:tame}
  X_0^VY_0^{-U}\lambda^k=(-1)^{UV}.
\end{equation}

If $U=V=0$, algebraic independence and~\eqref{eq:tame} give $k=0$.
Otherwise put $g=\gcd(|U|,|V|)>0$ and $(r,s)=(U/g,V/g)$.
The identity $A(\lambda;X,Y)=0$ holds on $D$ by incidence. At least
two distinct exponent pairs must have minimum order $Ua+Vb$, since
the leading terms cancel. Hence $(r,s)$ exposes an edge $E$, and
$\theta=X_0^sY_0^{-r}$ is a root of $F_E(\lambda,T)$. It follows that
for some pair $(n,d)$ on this edge,
\[
  \theta^d\lambda^n=(-1)^{drs},\qquad
  \theta^g\lambda^k=(-1)^{UV}.
\]
Raise the second identity to the power $d$ and divide by the
$g$th power of the first. Since $UV=g^2rs$, this gives
\[
 \lambda^{dk-gn}=(-1)^{dg(g-1)rs}=1 .
\]
Algebraic independence gives $dk=gn$. In fact $d$ divides $g$
because $\gcd(d,n_1,\ldots,n_m)=1$. In particular every order
vector $k$ belongs to the rational span of the edge vectors.

Suppose this span were proper. There would be a nonzero $w\in\ZZ^m$
orthogonal to every edge vector. The order of $z^w$ at every point of
$D$ would be $w^{\mathsf T}k=0$. A meromorphic function without poles
on a connected compact Riemann surface is constant. But on the germ
\eqref{eq:germ} we have
\[
  \left.\frac{d}{dX}z^w\right|_{X=0}
   =-\sum_i w_i\epsilon_i\lambda_i\ne0,
\]
a contradiction. The vectors $n$ depend on the symbolic
factorization alone, so their span is independent of the weights.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weights}]
The statement about the Newton polygon follows from
Proposition~\ref{prop:factor}. Return to arbitrary $\lambda\in(\T)^m$.
For each edge root $\rho$, some pair $(n,d)$ satisfies
$\rho^d\lambda^n=\pm1$, so $\rho^{2d}$ belongs to the group generated
by the weights. Conversely, each factor in~\eqref{eq:factor} has
positive degree and nonzero constant term after specialization. Choosing
one of its roots gives $\lambda^{2n}=\rho^{-2d}$. By
Theorem~\ref{thm:factor} the lattice generated by all $2n$ contains a
positive multiple of every $e_i$, as one sees by clearing denominators
in a rational basis expansion. Thus a positive power of every weight
belongs to the group generated by the roots. For a finite product of powers of generators, take a common
multiple of the corresponding exponents. This gives both inclusions
in~\eqref{eq:saturation}. Both $\mu_\infty$ and
$\mathbb S^1$ are saturated subgroups of $\T$, giving the two criteria.
\end{proof}

\begin{corollary}[Monomial specializations]\label{cor:monomial}
For $\nu\in\ZZ_{>0}^m$, form the Newton polygon and edge
polynomials of $A_\nu$ in~\eqref{eq:monomial} as in~\eqref{eq:edge}.
Theorems~\ref{thm:weights} and~\ref{thm:factor} hold for these
objects with $\sum_i\nu_i n_{j,i}=d_js$ in place of
$\sum_i n_{j,i}=d_js$ and with $\nu^{\mathsf T}$ in place of
$\one^{\mathsf T}$ in the definition of $\Delta_C$.
No coprimality condition on the $\nu_i$ is needed.
\end{corollary}
\begin{proof}
The product coordinate in~\eqref{eq:monomial} comes from $R_\nu$ in
Proposition~\ref{prop:ratios}, since $X\mapsto qX$ shifts $x_i$ by
$q^{\nu_i}$ on this specialization. Lemma~\ref{lem:incidence} applies with $S_0=\{0,\nu\}$. For the approximation in
Lemma~\ref{lem:limit} use $|\lambda_i^{(k)}X_k^{\nu_i}|$ in the
error bound. Replace $z^\one$ by $z^\nu$ and $r$ in $b_i(v)$ by
$r\nu_i$. The equations are now completed by $\nu^{\mathsf T}v=s$.
With $M=dr\nu+Cn$, multiplication in~\eqref{eq:rowlimit} gives
the same sign, since $dr\nu^{\mathsf T}n=d^2rs$, and the coordinate
part is $X_k^{ds}(z^\nu)^{-dr}$. Thus the same leading equation
and nonvanishing follow.

The germ has $z_i=1-\epsilon_i\lambda_i X^{\nu_i}
+O(X^{\nu_i+1})$. For algebraically independent weights and any
$0\ne w\in\ZZ^m$, the coefficient of $X^b$ in $z^w$, where
$b=\min_{w_i\ne0}\nu_i$, is
$-\sum_{\nu_i=b}w_i\epsilon_i\lambda_i\ne0$.
Taking $w=\nu$ proves nonconstancy of $Y$, hence two-dimensionality
as before. The argument using Rouch\'e's theorem now gives the same
factorization. In Lemma~\ref{lem:vertices} all $e_i$ remain available
and every entry of $\nu$ is nonzero, so the lattice and independence
conditions hold. The row-zero contribution to $\gamma_j$ becomes
$\nu_j(h_0-k)$, and the $X$-exponent becomes $\nu^{\mathsf T}p$.
The pair $(p,k)$ still determines the original monomial.

Finally, apply Lemma~\ref{lem:symbol} on the solution curve
with $Y=z^\nu$. Now $V=\nu^{\mathsf T}k$, and the same tame
symbol calculation gives~\eqref{eq:tame}. The nonzero coefficient of $X^b$ above rules out
constant $z^w$ in the spanning argument. The group calculation is
unchanged.
\end{proof}

\section{The coordinate symbol on a plane factor}\label{sec:transfer}

Fix the field $k$ and data of Theorem~\ref{thm:integral}. We first
explain why the limiting relations~\eqref{eq:four} can be realized
simultaneously at every torus point of the resultant. At the generic
point of a factor we then control the degree of descent by counting
branches of a transverse family.

\subsection{Compatible limits of all rows}

Use the notation $D,\mathcal Z,f_i$ of Lemma~\ref{lem:incidence}
with $S_0=\{0,\nu\}$ and base field $k$. Thus $D=\sum_{i=0}^m|S_i|$
counts distinct exponents within each row, and
$H=\{c\in\mathbb A_k^D:R(c)=0\}$ is the closure of the image of
$\mathcal Z$ under projection to the coefficients. Indeed, the
parametrization is defined over $\QQ$ and its ideal of relations
commutes with extension of the ground field. In this section $R$
denotes the universal equation for these supports.

\begin{proposition}\label{prop:closedlift}
Let $F/k$ be a field extension and $x,y\in F^\times$ with
$A_\nu(\lambda;x,y)=0$. Over a finite extension $L/F$ there exist
$\xi_i\in L^\times$ such that $\xi^\nu=y$ and
\eqref{eq:four} holds with $H_i=\epsilon_i\lambda_i x^{\nu_i}\xi^{C_i}$.
\end{proposition}
\begin{proof}
On the universal incidence variety record the projective coordinates
\[
 [1:z^\nu],\qquad [1:z_i:z^{C_i}]\quad(1\le i\le m)
\]
in addition to the coefficients. Take the closure of this image in
$\mathbb A^D_k\times\mathbb P^1_k\times(\mathbb P^2_k)^m$.
Projection to the coefficient space is proper, and the image is
$H$. Thus the specialized coefficient tuple has a point above it
over an algebraic closure $\overline F$. At coincident exponents the
corresponding projective coordinates remain equal on the closure.

In each projective row, the coordinates satisfy the linear equation
given by the specialized coefficients. We use the three labelled
coefficients $1,-1,-\epsilon_i\lambda_i x^{\nu_i}$ even in a row
with a repeated exponent. All are nonzero, so at least two coordinates
survive, meaning that they are nonzero. Both coordinates of row zero
survive, with second-to-first ratio $y$.

For every pair of surviving coordinates in the same row, assign their
ratio to the difference of the corresponding exponents, in the same
order. These assignments define a homomorphism from the subgroup of
$\ZZ^m$ generated by all such differences to $\overline F^\times$.
Indeed, an integral relation among the differences gives a product of
ratios equal to one on the original incidence variety. Clearing
denominators gives a multihomogeneous identity on its closure, and
the denominators at the chosen point are nonzero. By Smith normal
form the homomorphism extends to $\ZZ^m$, since roots can be taken
in $\overline F^\times$. Let $\xi_i$ be the images of the $e_i$.

We have $\xi^\nu=y$. The surviving entries of each other row are
proportional to the corresponding entries of $(1,\xi_i,\xi^{C_i})$.
The three possible pairs and the full triple give precisely
\eqref{eq:four}. The finitely many $\xi_i$ generate a finite extension
of $F$.
\end{proof}

We use the transfer $\operatorname{cor}_{L/F}:K_2^M(L)\to K_2^M(F)$
for a finite field extension, the restriction $\operatorname{res}_{L/F}$
from $K_2^M(F)$ to $K_2^M(L)$ induced by inclusion, and the norm
$\Nm_{L/F}:L^\times\to F^\times$ given by the determinant of
multiplication on the $F$-space $L$.
For $a\in F^\times$, $b\in L^\times$ and $\eta\in K_2^M(F)$,
the projection formula~\cite[III.7.5.2--III.7.5.3]{Weibel} gives
\begin{equation}\label{eq:projection}
 \operatorname{cor}_{L/F}\{a,b\}=\{a,\Nm_{L/F}(b)\},\qquad
 \operatorname{cor}_{L/F}\operatorname{res}_{L/F}\eta=[L:F]\eta .
\end{equation}
If all $\lambda_i^N=1$, Lemma~\ref{lem:symbol} and
Proposition~\ref{prop:closedlift} give $N{[L:F]}\{x,y\}=0$.
The degree of this extension is unspecified. To recover $e_P$
we count all branches over the generic point.

\subsection{A transverse family of systems}

Let $P$ be a factor in~\eqref{eq:decomp}, $K=K_P$ and $e=e_P$.
Here and in the branch count, $X,Y$ denote elements of $K$.
We need a common root defined over the function field of $H$
itself. We give the derivative argument of
\cite[arXiv version, Lemma~3.9 and Proposition~3.10]{DS}
in our affine coordinates so that it applies directly over $k$.

At a general point $(c,z)$ of $\mathcal Z$, the image $c$ is smooth
on $H$ and any $m$ of the $m+1$ differentials $d_z f_i$ are
independent. Smoothness follows from dominance and characteristic
zero. For independence, evaluate at $z=\one$ with $f_0=1-z^\nu$
and $f_i=1-z_i$ for $i>0$. The resulting rows are
$-\nu^{\mathsf T}$ and $-e_i^{\mathsf T}$, and every $\nu_i$ is
nonzero. These open conditions hold together by irreducibility.
Solving for the constant coefficients shows that the $f_i$
generate the incidence ideal in the ambient Laurent polynomial
ring. Write $R=\sum_{i=0}^m U_i f_i$ in this ring and put
$u_i=U_i(c,z)$. At $(c,z)$ the ambient differentials thus satisfy
$dR=\sum_i u_i\,df_i$. Comparing components gives
\[
 \frac{\partial R}{\partial c_{i,a}}(c)=u_i z^a\quad(a\in S_i),
 \qquad \sum_{i=0}^m u_i\,d_z f_i=0 .
\]
The scalars $u_i$ are not all zero since $dR(c)\ne0$. Independence
of every $m$ rows makes each $u_i$ nonzero. Hence
\[
 z_i=\frac{\partial R/\partial c_{i,e_i}}{\partial R/\partial c_{i,0}}
       \quad (1\le i\le m).
\]
These rational functions of $c$ satisfy all the equations on a
dense subset and hence in $k(H)$. They define a section of the
incidence projection on $H\setminus Z$ for a proper closed subset
$Z\subset H$, with $\dim Z\le D-2$.

\begin{lemma}\label{lem:transverse}
There is a polynomial coefficient tuple $c(u)$ over $K$ with $c(0)$
the tuple of~\eqref{eq:monomial} at $(X,Y)$, and a vector $b\in K^D$,
such that for
\[
 G(u,t)=R(c(u)+tb)
\]
one has $\ord_{u=0}G(u,0)=e$. Each irreducible plane curve over $K$
in $G=0$ through $(0,0)$ has a common torus root of the corresponding
system defined over its own function field.
\end{lemma}
\begin{proof}
At the generic point of $P=0$ some partial derivative of $P$ is
nonzero, by characteristic zero and irreducibility. Translate that
coordinate by $u$ in~\eqref{eq:monomial} and call the resulting
coefficients $c(u)$. The factor $P$ has a simple zero on this
transverse line. The other factors and the Laurent unit are nonzero
at $u=0$. This gives the order $e$.

For $t\ne0$, the space of triples $(u,t,b)$ with $c(u)+tb\in Z$
is isomorphic over $K$ to
$\mathbb A^1_K\times\mathbb G_{m,K}\times Z_K$, via the change of
variables $b\mapsto c(u)+tb$. Here $\mathbb G_{m,K}$ is the
multiplicative group and $Z_K$ denotes extension of scalars.
The dimension is at most $1+1+(D-2)=D$. Project to the $D$
coordinates of $b$. Components that do not dominate the target
can be avoided. On each dominant component the general fiber has
dimension zero by the fiber dimension theorem. Thus on a nonempty
open set of choices of $b$ there are only finitely many geometric
pairs $(u,t)$ with $t\ne0$ mapping into $Z$. This open set contains
a $K$-point because $K$ is infinite. No curve component is contained in $t=0$, since
$G(u,0)\ne0$ as a polynomial. Each generic point therefore lies
over $H\setminus Z$ and the section supplies the required root.
\end{proof}

\subsection{Counting the branches}

Factor $G$ over $K$ and denote the distinct irreducible factors
through the origin by $G_j$, with multiplicities $m_j$.
Let $D_j$ be the normalization of $G_j=0$. For a closed point
$Q\in D_j$ over $(0,0)$ write $k_Q$ for the residue field,
$f_Q=[k_Q:K]$ and $b_Q=\ord_Q(t)>0$. We claim that
\begin{equation}\label{eq:length}
  e=\sum_j m_j\sum_{Q\mid(0,0)} b_Q f_Q .
\end{equation}
Indeed, $\ord_{u=0}G_j(u,0)$ is the length of $\mathcal O/(t)$
for the local ring $\mathcal O$ of $G_j=0$ at the origin, since
$\mathcal O/(t)=K[u]_{(u)}/(G_j(u,0))$.
The normalization $\widetilde{\mathcal O}$ of $\mathcal O$ is finite,
and passing
to it preserves this length as an $\mathcal O$-module. To see this,
apply multiplication by $t$ to
$0\to\mathcal O\to\widetilde{\mathcal O}\to
\widetilde{\mathcal O}/\mathcal O\to0$.
On the finite-length quotient the kernel and cokernel have the same
length, while on the first two terms multiplication by $t$ is
injective. The quotient $\widetilde{\mathcal O}/(t)$ is the product of its local
factors at the points $Q$. In each discrete valuation ring, $t$
is a unit times a uniformizer to the power $b_Q$. The filtration
by powers of that uniformizer has $b_Q$ successive quotients
isomorphic to $k_Q$, each of length $f_Q$ over $\mathcal O$
\cite[Tags 0BXR and 02MJ]{Stacks}. Summing with multiplicities proves
\eqref{eq:length}. The residue degrees are needed since $K$ need
not be algebraically closed.

\begin{proof}[Proof of Theorem~\ref{thm:integral}, except for sharpness]
Choose the root $z$ over the function field of $D_j$ from
Lemma~\ref{lem:transverse}. At $Q$ choose a uniformizer $\pi$ and set
\[
 d_i=\ord_Q z_i,\qquad \xi_{i,Q}=\overline{\pi^{-d_i}z_i}\in k_Q^\times,
\]
where the bar denotes reduction at $Q$. Write $d=(d_i)_{i=1}^m$
and $\xi_Q=(\xi_{i,Q})_{i=1}^m$. The two coefficients of
row zero are units with residues $Y,-1$. Hence
$\nu^{\mathsf T}d=0$ and $\xi_Q^\nu=Y$.
In row $i$ the three labelled coefficients are units with residues
$1,-1,-\epsilon_i\lambda_i X^{\nu_i}$. When two exponents coincide,
assign the perturbation of their sum to the constant or linear
coefficient as in Lemma~\ref{lem:limit}. This works even if the
merged coefficient has zero residue.

The three summands have orders $0,d_i,(Cd)_i$. Multiply the row by
$\pi^{-\min\{0,d_i,(Cd)_i\}}$ and reduce at $Q$. The minimum is
attained at least twice. With $H_i=\epsilon_i\lambda_i
X^{\nu_i}\xi_Q^{C_i}$ the surviving terms give one of the four
relations~\eqref{eq:four}. Lemma~\ref{lem:symbol} over $k_Q$ and
the transfer~\eqref{eq:projection} give
\[
 f_Q\{X,Y\}=-\sum_i\{\lambda_i,\Nm_{k_Q/K}(\xi_{i,Q})\}
 \qquad\text{in }K_2^M(K).
\]
Multiply by $m_j b_Q$ and sum. By~\eqref{eq:length} the left side
is $e\{X,Y\}$. The right side is $-\sum_i\{\lambda_i,a_i\}$ with
\[
 a_i=\prod_j\prod_{Q\mid(0,0)}
       \Nm_{k_Q/K}(\xi_{i,Q})^{m_j b_Q}.
\]
Taking the same product of norms in $\xi_Q^\nu=Y$ gives
$\prod_i a_i^{\nu_i}=Y^e$, proving~\eqref{eq:transfer}.
If $\lambda_i^N=1$ for every $i$, multiplication by $N$ gives
\eqref{eq:order}. Section~\ref{sec:sharp} establishes sharpness.
\end{proof}

\section{Three-manifold factors}\label{sec:manifolds}

We first relate the coordinate symbol of an irreducible factor to
the roots on the edges of a product. We then show how to combine
finitely many three-manifold realizations without changing boundary
coordinates.

\subsection{From torsion to edge roots}

\begin{lemma}\label{lem:tame}
Let $B\in\CC[X^{\pm1},Y^{\pm1}]$ have two-dimensional Newton
polygon. If $\{X,Y\}$ is torsion in $K_2^M(K_P)$ for every
irreducible factor $P$ of $B$, with $k=\CC$, then $B$ is tempered.
\end{lemma}
\begin{proof}
Take an edge with primitive inward normal $(r,s)$ and a root $\rho$
in the coordinate $T=X^sY^{-r}$. Choose integers $p,q$ with
$pr+qs=1$. The substitutions
\[
 t=X^pY^q,\qquad X=t^r T^q,\qquad Y=t^s T^{-p}
\]
give an invertible monomial change of variables. In each factor
remove the least power of $t$ and then set $t=0$. Since the
resulting initial forms multiply, the root $\rho$ occurs for at
least one irreducible factor $P$.

The transformed equation of $P$ after removing the least power of
$t$ defines a curve in $\mathbb A^1_{\CC}\times\T$ passing through
$(0,\rho)$ with no component in $t=0$. On its normalization choose a
point above $(0,\rho)$ with valuation $v$. Write $b=v(t)>0$.
Then $T$ is a unit with residue $\rho$ and
$v(X)=rb$, $v(Y)=sb$. Hence
\[
 \partial_v\{X,Y\}=(-1)^{b^2rs}\rho^b.
\]
The left side is torsion, so $\rho$ is a root of unity. This argument
allows the Newton polygon of $P$ itself to be a segment.
\end{proof}

\subsection{Realizing a finite family}

We use two facts about $E(\Man)$ as defined in Section~\ref{sec:intro}.
It is defined over $\Qbar$, since boundary eigenvalues and a common
eigenline can be recorded by algebraic equations over $\QQ$ using a
finite presentation of $\pi_1(\Man)$. Projecting this incidence variety and applying Chevalley's theorem
shows that the image before closure is constructible. On any curve
component, discard the other components. The remaining image is dense
and constructible there, so it contains a nonempty open subset. Also $\dim E(\Man)\le1$. For an irreducible three-manifold
this is the case of one torus in~\cite[arXiv version,
Proposition~12]{Tillmann}. In general one can retain the irreducible
summand with boundary~\cite[arXiv version, p.~5]{LM}. Restricting
representations to this summand preserves the boundary data, and
each representation extends by the trivial representation on the
closed summands, by the free product description of the fundamental
group.

\begin{proposition}\label{prop:joint}
Let $P_1,\ldots,P_l$ be pairwise nonassociate irreducible Laurent
polynomials over $\CC$. Suppose that for each $j$ there exists a
marked three-manifold $\Man_j$ with $P_j\mid A_{\Man_j}$. There is a
single marked three-manifold $\Man$ with
$\prod_{j=1}^l P_j\mid A_\Man$.
\end{proposition}
\begin{proof}
Each curve $P_j=0$ is defined over $\Qbar$ since it is an irreducible
component of $E(\Man_j)$ and $\Qbar$ is algebraically closed. Choose
a pair $(x_j,y_j)$ in the actual eigenvalue image on that curve,
generic over $\Qbar$. Indeed, the open subset just described contains
uncountably many complex points, and only countably many are algebraic
over $\QQ$. On a curve any point outside this countable set is
generic over $\Qbar$, since a proper closed subset defined over
$\Qbar$ is finite with algebraic coordinates. Choose a representation realizing the pair,
with boundary matrices $g_j,h_j$ in the specified order.

For a discrete group $G$ and commuting $g,h\in G$, define
$\psi:\ZZ^2\to G$ by $\psi(i,j)=g^ih^j$. The torus class is
\[
 c_G(g,h)=\psi_*[T^2]\in H_2(G,\ZZ),
\]
where $[T^2]$ generates $H_2(\ZZ^2,\ZZ)$ with the orientation of
the ordered standard basis. In the integral bar complex this class
is represented by $[g\mid h]-[h\mid g]$. By Liechti and March\'e
\cite[arXiv version, Proposition~2.1(ii), (iv)]{LM},
$c_G(g,h)=0$ if and only if the pair extends to a representation
of the fundamental group of a compact orientable three-manifold
with boundary a single marked torus.

Let $S=\SL_2(\CC)$ with the discrete topology and take
$G=S^l$, $g=(g_j)_j$, $h=(h_j)_j$. We have
$c_S(g_j,h_j)=0$ for every $j$. The group $S$ is perfect, meaning $S=[S,S]$.
Indeed, the upper and lower elementary matrices generate $S$,
and conjugating them by $\operatorname{diag}(2,1/2)$ multiplies
their parameters by $4$ and $1/4$, respectively. Thus every such
matrix is a commutator. Since $H_1(S,\ZZ)=0$, the integral
K\"unneth formula for classifying spaces
\cite[Theorem~3B.6]{Hatcher} gives an isomorphism induced by
the projections
\[
 H_2(G,\ZZ)\ \longrightarrow\ \bigoplus_{j=1}^l H_2(S,\ZZ).
\]
Indeed the mixed terms in degree two vanish and the degree-zero
groups are free, so there are no torsion terms in the formula.
By naturality the projections take $c_G(g,h)$ to the classes
$c_S(g_j,h_j)$. Hence $c_G(g,h)=0$.

The same criterion supplies a three-manifold $\Man$ and a representation
$\pi_1(\Man)\to G$ with boundary pair $g,h$. Keep the connected component
with boundary. Projection to each copy of $S$ realizes $(x_j,y_j)$
on $\Man$. As $E(\Man)$ is defined over $\Qbar$ it contains each curve
$P_j=0$ by genericity. Its dimension bound makes each curve an
irreducible component. This proves the asserted divisibility.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:top}]
The equivalence of (1) and (2) follows from
Theorem~\ref{thm:weights} and Corollary~\ref{cor:monomial}.
Theorem~\ref{thm:integral} over $\CC$ gives (1) $\Rightarrow$ (3),
and Lemma~\ref{lem:tame} gives (3) $\Rightarrow$ (2).

For an irreducible Laurent polynomial $P$ over $\Qbar$, the criterion
of Guilloux and March\'e~\cite[Definition~5.1 and Proposition~5.2]{GM}
is
\[
 P\mid A_\Man\text{ for some }\Man
 \quad\Longleftrightarrow\quad
 \{X,Y\}=0\ \text{in } K_2^M(\Qbar(P))\otimes_{\ZZ}\QQ ,
\]
where $\Qbar(P)$ denotes $K_P$ over $\Qbar$. We use Matsumoto's
theorem~\cite[III, Theorem~6.1]{Weibel} to identify Milnor $K_2$ with the $K_2$ of fields used in that criterion.

Under (1) all weights lie in $\Qbar$. Factor $A_\nu$ over $\Qbar$.
The resulting irreducible factors remain irreducible over $\CC$ because $\Qbar$ is
algebraically closed. Thus, up to Laurent units, this list already
accounts for every complex factor. Applying
Theorem~\ref{thm:integral} over $\Qbar$ gives the required torsion
in each $\Qbar(P)$, hence (4). Conversely, under (4) every factor
can be defined over $\Qbar$ up to a Laurent unit. The criterion gives
torsion over $\Qbar(P)$. Its image under the map induced by
$\Qbar(P)\hookrightarrow\CC(P)$ is torsion, giving (3). Finally, Proposition~\ref{prop:joint}
implies (4) $\Rightarrow$ (5), and (5) implies (4) by divisibility.
\end{proof}

\section{Peripheral representations of knot groups}\label{sec:peripheral}

The class $c_G(g,h)$ of Section~\ref{sec:manifolds} detects whether
a commuting pair extends over a three-manifold. For a knot in $S^3$
we must also arrange that the meridian normally generates the target
of an epimorphism. We first do this over a field and then explain
how to preserve finitely many representations on one hyperbolic knot.

\subsection{Diagonal pairs over a field}

We use the following case of the Johnson--Livingston theorem
\cite{JL}, in the formulation of Kurlin and Lines
\cite[Definitions~1.2--1.3 and Theorems~1.4--1.5]{KL}.
Let $H$ be a finitely generated perfect group, so $H'=H$ for the
commutator subgroup $H'$. Let $g,h\in H$ commute and suppose
that $g$ normally generates $H$, that is,
$H=\langle u g u^{-1}:u\in H\rangle$. If $c_H(g,h)=0$, there is a knot $Q$
and an epimorphism $\pi_Q\to H$ sending $(\mu,\ell)$ to $(g,h)$.
Indeed, expressing a finite generating set as products of conjugates
of $g$ and their inverses shows that finitely many conjugates suffice.
This is the meridional system condition. Also $h\in H'$ and
$H/H'=1$, so the obstruction group
$H_3(H/H',\ZZ)/\operatorname{im}H_3(H,\ZZ)$ is zero.
It is Theorem~1.5 of~\cite{KL} that specifies the preferred longitude.

For a commutative ring $R$ with identity, put $U(b)=I_2+bE_{12}$ and
$W(b)=I_2+bE_{21}$ for $b\in R$, with $E_{ij}$ the matrix units. A representation over $R$
will mean a homomorphism to $\SL_2(R)$.
Use $D(a)=\operatorname{diag}(a,a^{-1})$ for $a\in R^\times$.
Let $[u,v]=uvu^{-1}v^{-1}$.

\begin{lemma}\label{lem:diagonal}
Let $F$ be a field of characteristic zero and $a,b\in F^\times$
with $a^2\ne1$. Some knot realizes $(a,b)$ diagonally over $F$ if and
only if
\begin{equation}\label{eq:diagcrit}
 2\{a,b\}=0\quad\text{in }K_2^M(F).
\end{equation}
If this holds, then for each integer $r\ge0$ there is a knot $Q$ with a
representation over $F[s_1,\ldots,s_r]$ having this constant
peripheral pair and containing $U(1),W(1)$ and all $U(s_i)$ in
its image.
\end{lemma}

\begin{proof}
Set $S=\SL_2(F)$, $g=D(a)$ and $h=D(b)$. We spell out why the
factor two in~\eqref{eq:diagcrit} suffices in rank two.
Since $F$ is infinite, Hutchinson's description of the second
homology of $\SL_2(F)$ applies
\cite[arXiv version, Theorems~3.8--3.9 and proof of Corollary~4.2]{Hutch}.
Let $I(F)$ be the ideal of even-dimensional classes in the Witt
ring of $F$. Write $\langle\!\langle u,v\rangle\!\rangle$ for the
class of the form $\langle 1,-u\rangle\otimes\langle1,-v\rangle$.
Under the injection
$H_2(S,\ZZ)\hookrightarrow K_2^M(F)\times I(F)^2$ of that reference,
the bar cycle $[g\mid h]-[h\mid g]$ has image
\[
 \bigl(\{a,b\}-\{b,a\},\
      \langle\!\langle a,b\rangle\!\rangle-
      \langle\!\langle b,a\rangle\!\rangle\bigr)
 = (2\{a,b\},0).
\]
Indeed, the cycle corresponds to the quotient of the two unstable
symbols $c(a,b)$ and $c(b,a)$ in Hutchinson's notation. Interchanging
the tensor factors preserves the form, while interchanging the
entries of a Milnor symbol changes its sign. Thus $c_S(g,h)=0$
is equivalent to~\eqref{eq:diagcrit}. Any representation extending over a knot
exterior kills the boundary class, proving necessity.

Assume~\eqref{eq:diagcrit}. In the integral bar complex of $S$
choose a finite $3$-chain bounding the cycle
${[g\mid h]-[h\mid g]}$.
Put $t=a^2-1$ and $d=D(t^{-1})$. Express the finitely many matrices
in this chain, together with $g,h,d$, as products of upper and lower
elementary matrices over $F$, using Gaussian elimination.
In $\SL_2(F[s_1,\ldots,s_r])$ let $H$ be generated by these
elementary factors and $U(1),W(1),U(s_1),\ldots,U(s_r)$.
The same chain has the same boundary in $H$, so $c_H(g,h)=0$.
This choice of generators avoids any assumption that inclusion
of a subgroup induces an injection on second homology.

For every upper or lower generator, respectively, we have
\begin{equation}\label{eq:double}
 U(u)=d[g,[g,U(u)]]d^{-1},\qquad
 W(u)=d^{-1}[g^{-1},[g^{-1},W(u)]]d .
\end{equation}
Indeed, conjugation by $g$ on upper matrices and by $g^{-1}$ on
lower matrices multiplies the parameter by $a^2$. Each commutator
therefore multiplies it by $t$, and the outer conjugation multiplies
it by $t^{-2}$. Thus every generator belongs both to $H'$ and to the
normal closure of $g$. Applying the peripheral realization theorem
to $H$ gives the desired epimorphism. At $r=0$ this is a realization
over $F$.
\end{proof}

\subsection{Preserving a finite list of representations}

For oriented knots $J,K$ write $J\le_{\rm rib}K$ if they cobound
a smooth annulus in $S^3\times[0,1]$ with $J$ at height zero and
$K$ at height one and with the height function Morse without
interior local maxima. We say a homomorphism of knot groups preserves
the peripheral pair if it sends the meridian and preferred longitude
to their counterparts up to simultaneous conjugation.

\begin{lemma}\label{lem:combine}
Given knots $Q_1,\ldots,Q_l$, a knot $J$ and $V>0$, there is
a hyperbolic knot $K$ of volume greater than $V$ with
$J\le_{\rm rib}K$ and epimorphisms
from $\pi_K$ to $\pi_J$ and to every $\pi_{Q_i}$ preserving the
peripheral pairs.
In particular one may take $K$ ribbon by choosing $J$ to be the
unknot.
\end{lemma}
\begin{proof}
Write $-Q$ for the reverse mirror of $Q$. Form
\[
 K_*=J\ \#\ \mathop{\#}_{i=1}^{l} (Q_i\#(-Q_i)).
\]
The group of a connected sum is the amalgamated product identifying
the meridians, and its preferred longitude is the ordered product
of the preferred longitudes~\cite[Proposition~2.5]{Eis}.
Retain any one summand and map the groups of all other summands
by abelianization to the cyclic group generated by the retained
meridian. Their longitudes become trivial. This gives the required
epimorphisms from $\pi_{K_*}$.

To see the concordance, write $Q$ as the closure of a properly
embedded arc $\alpha:[0,1]\to B^3$ by a trivial arc. Arrange that
$\alpha$ meets the boundary transversely and that $|\alpha(u)|^2$
has only nondegenerate interior critical points with distinct
critical values. The disk
$(\alpha([0,1])\times\mathbb R)\cap B^4$ has boundary $Q\#(-Q)$
by reflection across the equator. On this disk the squared radius
$|\alpha(u)|^2+v^2$ is Morse with no interior local maximum. Cut
at a regular level just above its lowest minimum. The lower boundary
is an unknot, so the remaining annulus gives a ribbon concordance.
Taking connected sums of these annuli and the product annulus of
$J$ along monotone arcs introduces no critical points and gives
$J\le_{\rm rib}K_*$.

By Silver and Whitten~\cite[p.~1451 and Theorem~2.2(i), (iii), (iv)]{SW},
there is a hyperbolic $K$ of volume greater than $V$ with
$K_*\le_{\rm rib}K$ and an epimorphism $\pi_K\to\pi_{K_*}$
preserving the peripheral pair. Stack the concordances and compose
the epimorphisms.
\end{proof}

After conjugating each epimorphism once, the images of the two
peripheral elements are exactly the chosen peripheral pair.
Precomposition with these epimorphisms preserves the image of
every representation, including representations over polynomial
rings. A word with a prescribed matrix value can be lifted along
the epimorphism. Thus a single knot can carry the entire finite list,
with different representations for different data.

\section{The smallest field of realization}\label{sec:fields}

For a noncentral diagonal meridian, Lemma~\ref{lem:diagonal}
reduces realization to the vanishing of one symbol. We identify
the extension that kills this symbol and then show why its degree
cannot in general be read off from its tame symbols.

\subsection{The cyclic extension and its ramification}

\begin{proof}[Proof of Theorem~\ref{thm:field}]
Write $F=K_P=k(P)$ for $k=\Qbar$ or $\CC$, and put
$\beta_P=2\{X,Y\}$ and $d=d_P=\ord(\beta_P)$. For a quiver
factor with weights of common exponent $N$, \eqref{eq:order} gives
$d\mid Ne_P/\gcd(Ne_P,2)$.
Only the finiteness of $d$ is needed below.
For $M=XY^n$ and $L=Y$ we have
\[
  2\{M,L\}=2\{X,Y\}+2n\{Y,Y\}=\beta_P
\]
by antisymmetry. At most one integer $n$ has $M^2=1$ in $F$,
since two would force $Y$ and then $X$ to be constant.
Since $P$ is irreducible, admissibility for $P$ means exactly
$M^2\ne1$ in $F$. Assume this from now on. By
Lemma~\ref{lem:diagonal}, some knot realizes the diagonal peripheral
pair $D(M),D(L)$ over an extension $E/F$ if and only if
$\beta_P$ vanishes in $K_2^M(E)$.

Fix a primitive $d$th root of unity $\zeta_d\in k$. For a field
$E$ containing $F$, write $K_2^M(E)[d]=\{\eta\in K_2^M(E):d\eta=0\}$.
The map
\begin{equation}\label{eq:kummer-symbol}
 E^\times/(E^\times)^d\ \longrightarrow\ K_2^M(E)[d],
 \qquad [a]\longmapsto\{\zeta_d,a\}
\end{equation}
is well defined by bilinearity and is an isomorphism. Indeed,
Suslin~\cite[Corollary~1.6 and Theorem~1.7, p.~226]{Suslin}
gives surjectivity and describes the kernel on $E^\times$.
Any element of that kernel is a $d$th power times a constant
algebraic over $\QQ$. Such a constant already has a $d$th root
in $\Qbar\subset E$. The assertion includes $d=1$.

Choose $a\in F^\times$ representing $\beta_P$ in
\eqref{eq:kummer-symbol} over $F$. Over any $E/F$ the same formula
shows that $\beta_P$ vanishes precisely when $a$ has a $d$th root
in $E$. Fix $\alpha^d=a$ in an algebraic closure of $F$ and set
$L_P=F(\alpha)$. Since $F$ contains all $d$th roots of unity,
$L_P$ is the splitting field of $T^d-a$ and its Galois group
embeds in the cyclic group of these roots via $\sigma\mapsto
\sigma(\alpha)/\alpha$.
By transfer~\eqref{eq:projection}, $[L_P:F]\beta_P=0$. Hence
$d\mid[L_P:F]$, and $T^d-a$ gives the reverse bound.
Thus $[L_P:F]=d$. Every realizing extension admits an $F$-embedding
of $L_P$, and inside the fixed algebraic closure all such embeddings
have the same image. This proves minimality and independence of the
choices. For $P$ over $\Qbar$ the degree is unchanged on extending
constants to $\CC$. The smooth projective curves with function fields
$F$ and $L_P$ are geometrically integral, so the finite map retains
its degree after base change. In particular $T^d-a$ remains irreducible over $\CC(P)$.
By~\eqref{eq:kummer-symbol}, the image of $\beta_P$ still has order
$d$, since a relation $a^j=b^d$ over $\CC(P)$ would give
$\alpha^j/b\in\{\zeta_d^i:0\le i<d\}$ and hence $d\mid j$.
The same root criterion proves minimality over $\CC(P)$.

For finitely many such pairs, choose a realization of each over its
own $L_P$. Taking $J$ to be the unknot in Lemma~\ref{lem:combine} preserves
these representations on one hyperbolic ribbon knot of arbitrarily
large volume. Extending scalars along $L_P\hookrightarrow E$ gives
sufficiency for the same knot over every $E$ admitting such an
embedding. Necessity holds for every knot.

Let $v$ be a closed point of the smooth projective model of $P$ and
$w$ a point above it on the curve of $L_P$. Use the same letters
for their normalized valuations. Let $e(w/v)$ denote the
ramification index, so $w|_{F^\times}=e(w/v)v$. For a uniformizer
$t$ at $v$, in the completion $k((t))$
write $a=t^h u$ with $h=v(a)$ and $u$ a unit. The residue field $k$
is algebraically closed of characteristic zero, so Hensel's lemma
gives a $d$th root of $u$. The completed extension is therefore
$k((t^{1/e}))$ with $e=d/\gcd(d,h)$, by B\'ezout's identity.
The inertia group $I_w$ consists of the automorphisms fixing $w$
and acting trivially on its residue field. Here that field is $k$,
so inertia is the whole decomposition group of the place.
Since $\partial_v\beta_P=\zeta_d^h$, we get
\begin{equation}\label{eq:field-ramification}
  |I_w|=e(w/v)=\frac{d}{\gcd(d,v(a))}
        =\ord(\partial_v\beta_P).
\end{equation}
Both $X$ and $Y$ are units on the normalization of the curve in the
torus, so the cover is finite \'etale there.
\end{proof}

More generally, put $M=X^pY^q$ and $L=X^rY^s$ for integers
$p,q,r,s$ with $\Delta=ps-qr\ne0$. Keeping $K_P$ as base field
and assuming $M^2\ne1$, bilinearity gives $2\{M,L\}=\Delta\beta_P$.
With $\alpha$ as in the proof and $g=\gcd(d_P,\Delta)$, the smallest field is
$K_P(\alpha^g)$ of degree $d_P/g$. Indeed the new symbol is
of order $d_P/g$, represented by $a^\Delta$ in~\eqref{eq:kummer-symbol}, and
$K_P(\alpha^\Delta)=K_P(\alpha^g)$ by B\'ezout's identity.
In particular every unimodular change with $M^2\ne1$ preserves the field.

\subsection{An everywhere unramified example}

Fix $k=\Qbar$ or $\CC$ and $N\ge1$. Take $C=(2)$, $\nu=(2N)$ and
a primitive $N$th root of unity
$\lambda$. Put $r=2N$. The equations become
\[
  X^r=\frac{1-z}{\lambda z^2},\qquad Y=z^r.
\]
The extension $k(z,X)/k(z)$ is cyclic of degree $r$, by the simple
zero at $z=1$ (Eisenstein's criterion) and the presence of all
$r$th roots of unity in $k$. In the other direction, the quadratic
in $z$ has discriminant $1+4\lambda X^r$, which has only simple
zeros and hence is not a square in $k(X)$. Its two roots
have distinct $r$th powers. Indeed a second root $\omega z$ with
$\omega^r=1$ would give $1-\omega z=\omega^2(1-z)$, forcing
$\omega=1$ since $z$ is nonconstant. Hence $k(X,Y)=k(X,z)$.

Up to sign the full resultant is
$P=\prod_{t^r=Y}(1-t-\lambda X^r t^2)$. To see that the ordinary
univariate resultant gives the primitive equation, note that a common
root at zero or infinity imposes two coefficient conditions. At a
generic common torus root the resultant vanishes simply, since the
two roots of the generic quadratic have distinct $r$th powers and
one can vary the constant term of the binomial. The ordinary
resultant is primitive since the product of the top coefficient
of the binomial squared and the constant coefficient of the
quadratic to the power $r$ occurs with coefficient one.
The displayed product
has degree two in $Y$ and constant coefficient one. The field
calculation therefore gives irreducibility and $e_P=1$.

In $K_P=k(X,z)$ we have $\{X,Y\}=-\{\lambda,z\}$ by the
Steinberg relation. The class of $z$ modulo $N$th powers has
order $N$. Indeed, if $z^b=f^N$ then $z^{2b}=f^r$. A generator
of the cyclic group over $k(z)$ multiplies $X$ by a primitive $r$th
root and $f$ by an $r$th root. The basis $1,X,\ldots,X^{r-1}$ has distinct eigenvalues for
this generator. Thus $f=c(z)X^j$ with $c(z)\in k(z)^\times$
and $0\le j<r$. In the identity
$z^{2b}=c(z)^r((1-z)/(\lambda z^2))^j$, comparing orders at
$z=1$ and $z=0$ in $k(z)$ yields
$j\equiv0\pmod r$ and $2b\equiv-2j\pmod r$, so $N\mid b$.
Apply~\eqref{eq:kummer-symbol} first with $\lambda$ of order $N$,
then with $\lambda^{-2}$ for $\beta_P=\{\lambda^{-2},z\}$. We get
\[
 \ord\{X,Y\}=N,\qquad d_P=\frac{N}{\gcd(N,2)},\qquad
 L_P=K_P(z^{1/d_P}).
\]
The ramification indices of $K_P/k(z)$ at zero and infinity are
$r/\gcd(r,2)=N$ and $r$, respectively, by the same local calculation
as in~\eqref{eq:field-ramification}. Thus every order of $z$ on
the complete curve is divisible by $N$. All tame symbols of
$\{X,Y\}$ are trivial, yet taking $N=2d$ gives an everywhere
unramified cyclic realization field of any prescribed degree $d$.

\section{Boundary values on a single knot}\label{sec:actual}

We begin with the restriction imposed by a meridian and then
construct representations at every point it allows. In particular,
the passage to a single knot must account for specializations
where a generic representation has poles.

\subsection{Meridians with a repeated eigenvalue}

If a knot representation has meridian eigenvalue $\pm1$, its
longitude eigenvalue belongs to $\{1,-1\}$. Indeed, a meridian
normally generates the knot group, as is seen by meridional filling
to obtain $S^3$. A central meridian matrix therefore forces a
central image, and the longitude lies in the commutator subgroup
and maps to $I_2$. Otherwise the meridian is conjugate to
$\epsilon U(1)$ with $\epsilon=\pm1$. A commuting matrix in
$\SL_2(\CC)$ is then of the form $\delta U(t)$ with
$\delta=\pm1$ and $t\in\CC$. Indeed, commuting with $U(1)$ forces
the lower left entry to vanish and the diagonal entries to agree.
The determinant is one. This proves the exclusion in~\eqref{eq:holes}.
It also excludes the two entire lines $M=\pm1$ as components
of a knot polynomial, since the actual image contains a dense
open subset of each curve component.

The four sign pairs that remain can all be realized with noncentral
meridian. Paoluzzi and Porti~\cite[arXiv version, Theorem~21]{PP}
constructed parabolic character components of arbitrarily large
dimension for certain Montesinos knots. Here we prescribe both
peripheral matrices and retain independent trace parameters.

\begin{lemma}\label{lem:parabolic}
For $\epsilon,\delta\in\{1,-1\}$ and an integer $r\ge0$, there is a knot $Q$
and a representation of $\pi_Q$ over $\QQ[t,s_1,\ldots,s_r]$ with peripheral pair
$(\epsilon U(1),\delta U(t))$ whose image contains
$U(1),W(1)$ and every $U(s_i)$.
\end{lemma}
\begin{proof}
Let $H$ be the subgroup of the special linear group of degree two
over this ring generated by
\[
 U(1),\ W(1),\ U(t),\ U(s_1),\ldots,U(s_r),\
 D(2),\ D(3),\ D(5).
\]
It contains $-I_2=(U(1)W(-1)U(1))^2$, so it contains the proposed
pair $g=\epsilon U(1)$ and $h=\delta U(t)$. We check normal
generation and perfectness together, and then compute the torus
class.
Let $N$ be the intersection of $H'$ with the normal closure of $g$.
For $b=2,3$ the commutators $[D(b),g]=U(b^2-1)$ lie in $N$.
Since $\gcd(3,8)=1$, this gives $U(1)\in N$. Conjugating by
$w=U(1)W(-1)U(1)$ gives $W(-1)\in N$. For $b=2,3,5$ the identities
\[
 W(-1/b)=D(b)W(-b)D(b)^{-1},\qquad
 D(b)=U(b)W(-1/b)U(b)w^{-1}
\]
put $D(b)$ in $N$, using normality in the first identity.
Taking commutators of $D(2),D(3)$ with $U(t)$ and each $U(s_i)$
and again using $\gcd(3,8)=1$ proves $N=H$.

For a central element $z$ the map $a\mapsto c_H(a,z)$ factors
through the abelianization. Indeed it is the cross product of
the class of $a$ in $H_1(H,\ZZ)$ with the generator of
$H_1(\ZZ,\ZZ)$, followed by the map induced by
$H\times\ZZ\to H$, $(u,j)\mapsto uz^j$. As $H'=H$, this class
vanishes. On an abelian subgroup the same cross product description
makes the torus class biadditive. Applying this to the subgroup
generated by $-I_2,U(1),U(t)$ gives $c_H(g,h)=c_H(U(1),U(t))$.
Inner automorphisms act trivially on group homology. Conjugation
by $D(b)$ for $b=2,3,5$ sends $U(u)$ to $U(b^2u)=U(u)^{b^2}$, so
\[
 c_H(g,h)=c_H(U(b^2),U(b^2t))=b^4c_H(g,h).
\]
Since $\gcd(2^4-1,3^4-1,5^4-1)=1$, we have $c_H(g,h)=0$.
The peripheral realization theorem of
Section~\ref{sec:peripheral} supplies the claimed representation.
\end{proof}

\subsection{Specialization and simultaneous realization}

\begin{proof}[Proof of Theorem~\ref{thm:actual}]
Fix the finite list and $r$ before choosing any knot. If the
required dimensions vary, take their maximum and then restrict to
coordinate subspaces. We first work with one pair $(B,n)$ and
take a point
$(x,y)\in V(B)$. By Proposition~\ref{prop:closedlift} and
Lemma~\ref{lem:symbol}, applied over the algebraically closed
field $\CC$,
\[
 \{x,y\}=-\sum_i\{\lambda_i,\xi_i\}=0.
\]
Indeed, choose $N$ with $\lambda_i^N=1$ for all $i$.
Writing $\xi_i=\eta_i^N$ with $\eta_i\in\T$ makes each summand
$\{\lambda_i^N,\eta_i\}=0$. This argument applies at singular
points and at points with no torus lift. Hence
$2\{xy^n,y\}=0$, and when $(xy^n)^2\ne1$ we can apply
Lemma~\ref{lem:diagonal}.

To cover these points using finitely many knots, fix a component
$P=0$ with $(XY^n)^2\ne1$ in $K_P=\CC(P)$. Over $L_P$ from
Theorem~\ref{thm:field}, apply Lemma~\ref{lem:diagonal} with its
$r$ polynomial parameters. The matrices of a finite generating set
have entries polynomial in the $s_i$, with coefficients rational
on the smooth projective curve of $L_P$. Delete the images of
their finitely many poles, as well as singular points of the plane
curve and points with $(xy^n)^2=1$. Every remaining point lifts to the covering curve by surjectivity
of the finite map to the normalized curve. At a lift the matrix
entries are polynomials in the $s_i$ over the local ring. The
inverse matrices have the same property because their determinants
are one. Evaluation therefore preserves all word identities, in
particular the relations, the peripheral pair and the chosen words
with values $U(1),W(1),U(s_i)$. At the finitely many omitted torus
points with $(xy^n)^2\ne1$, use the preceding pointwise argument
individually.

On a component with $(XY^n)^2=1$ identically there are no points
of the first type. On every component the remaining allowable
pairs are among the four sign pairs. Apply
Lemma~\ref{lem:parabolic} to them, for instance at $t=0$.
Lemma~\ref{lem:combine} now puts all these representations on
one hyperbolic ribbon knot of the required volume. Only finitely
many knots enter this step, one for each component treated
generically and one for each exceptional pair that still needs a
representation. If we prescribe a knot $J$ in place of the unknot,
we obtain $J\le_{\rm rib}K$ in place of the ribbon condition.

For each realized pair, evaluating the $s_i$ gives a morphism
from $\mathbb A^r_{\CC}$ to the character variety. Let $v_i,w$
be words with values $U(s_i),W(1)$, respectively. Then
\[
 \operatorname{tr}\rho(v_iw)-2=s_i .
\]
Thus the pullback from the coordinate ring of the character
variety onto $\CC[s_1,\ldots,s_r]$ is surjective, so the morphism
is a closed immersion. The image of each representation contains $U(1)$ and $W(1)$. Their integer powers are
Zariski dense in the respective one-parameter subgroups, which
generate $\SL_2(\CC)$. This proves all assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:knot}]
Condition (3) implies (2). For (2) $\Rightarrow$ (1), suppose
\eqref{eq:knot} holds and mark the exterior by
$(\mu\ell^{-n},\ell)$. Its polynomial in this basis is
$A_K(XY^n,Y)$ up to a unit, so Theorem~\ref{thm:top} forces all
weights to be roots of unity. The exclusion of the two lines
$M=\pm1$ proves admissibility, since $\phi_n$ sends each curve
$XY^n=\pm1$ onto the corresponding line.

For (1) $\Rightarrow$ (3), suppose all weights are roots of unity
and $n$ is admissible. The set $\mathcal H_n(B)$ is finite, since
$B$ has no common
component with $X^2Y^{2n}-1$. By Theorem~\ref{thm:actual} the
image under $\phi_n$ of a dense open subset of every component
lies in $\mathcal I_K$ for the same knot $K$. Thus the closure
of $\mathcal I_K$ contains all the transformed curves. The
dimension bound from
Section~\ref{sec:manifolds} makes each such curve a component.
The change of variables is invertible and $B$ is squarefree, so
\eqref{eq:knot} follows. Both the volume and simultaneous
requirements are preserved.
\end{proof}

Let $\mathcal E(B)$ denote the set of inadmissible integers. Each
$XY^n\pm1$ is irreducible and binomials belonging to distinct $n$
are nonassociate. Widths add under multiplication, since the
extremal coefficients in each variable multiply. Thus
\[
 \#\mathcal E(B)\le \mathrm{width}_X(B),\qquad
 \sum_{n\in\mathcal E(B)}|n|\le\mathrm{width}_Y(B).
\]
In particular $|n|>\mathrm{width}_Y(B)$ suffices for admissibility.
The finiteness requirement in Theorem~\ref{thm:knot} is essential.
Take a factor $P$ of positive $X$-width, which exists by
Theorem~\ref{thm:weights} and Corollary~\ref{cor:monomial}.
The polynomials $P(ML^{-n},L)$ are pairwise nonassociate. Otherwise
a nontrivial shear would preserve the finite set of differences
of their support exponents, which contains a vector with nonzero
first coordinate. Its orbit would be infinite. A fixed $A_K$ thus
cannot serve infinitely many $n$.

\begin{corollary}\label{cor:point}
A pair $(a,b)\in(\T)^2$ belongs to $\mathcal I_K$ for some
hyperbolic ribbon knot $K$ if and only if
\[
 \{a,b\}=0\ \text{in }K_2^M(\CC)
 \quad\text{and}\quad (a^2\ne1\ \text{or}\ b^2=1).
\]
Any finite list of such pairs can be realized on one such knot.
\end{corollary}
\begin{proof}
For $a^2\ne1$ the commuting matrices are simultaneously
diagonalizable, with a common eigenbasis of determinant one after
rescaling one vector.
Use Lemma~\ref{lem:diagonal} and unique divisibility of $K_2^M(\CC)$
\cite[III, Theorem~6.4]{Weibel}. For $a=\pm1$ the only possible
values are $b=\pm1$. Their symbols vanish by the same divisibility
result, and Lemma~\ref{lem:parabolic} realizes them. Apply
Lemma~\ref{lem:combine}.
\end{proof}

\begin{corollary}\label{cor:gm}
Let $B$ be any squarefree product of irreducible Laurent polynomials
over $\Qbar$ whose coordinate symbols are torsion over their
respective function fields. Then Theorem~\ref{thm:actual} holds for
$B$, and~\eqref{eq:knot} holds for some knot exactly when $n$ is
admissible. In particular this applies to every finite family of
three-manifold factors in Proposition~\ref{prop:joint}.
\end{corollary}
\begin{proof}
By the Guilloux--March\'e criterion used in
Section~\ref{sec:manifolds}, the torsion hypothesis holds for those
factors. In the proof of Theorem~\ref{thm:actual} it remains only
to supply the pointwise vanishing of the coordinate symbol.
Extend scalars to $\CC$ and choose a branch of the normalization
above a torus point. For a local parameter $\pi$ and valuation $v$,
send $f\ne0$ to its leading coefficient
$\overline{\pi^{-v(f)}f}$. This multiplicative map induces a
homomorphism on Milnor $K_2$. Indeed, if $f$ vanishes or has a pole,
the leading coefficient of $1-f$ is respectively one or the negative
of that of $f$. If $f$ is a unit, the two coefficients sum to one
unless the first is one. In all cases the image of the Steinberg
relation vanishes. The resulting symbol at the point is torsion
and thus zero in $K_2^M(\CC)$. On every component where $(XY^n)^2\ne1$ generically,
Theorem~\ref{thm:field} supplies the generic representation.
On the remaining components only sign pairs are allowed, and
Lemma~\ref{lem:parabolic} realizes them. The specialization and finite-family arguments
now prove~\eqref{eq:actual}, and the same closure and line
exclusion arguments as in Theorem~\ref{thm:knot} prove the
divisibility criterion.
\end{proof}

\subsection{The centralizer of a normal generator}\label{sec:bh}

We prove the algebraic assertion first. A trace pairing recovers
the coefficient of a commuting element wherever that pairing is
invertible. The other fibers require the normal generation
hypothesis. In these fibers all the group elements commute.

\begin{proof}[Proof of Theorem~\ref{thm:centralizer}]
Use $H,R,\mx,u$ as in the theorem. Write $h^*$ for the linear
anti-involution induced by $g\mapsto g^{-1}$ on the group algebra.
It descends to $H$ since it preserves the defining ideal.
For every $h\in H$, the element $h+h^*$ is a linear combination of
the traces $t_g$. Thus $R$ is exactly the fixed subspace of $*$,
since the trace generators are central and fixed. Call $w$ skew
if $w^*=-w$. For two skew elements $v,w$ put
\[
 \langle v,w\rangle=vw+wv\in R .
\]
In particular $v^2\in R$.

First, $H$ is a finite $R$-module. Choose generators
$g_1,\ldots,g_k$ of the group and set $w_i=g_i-g_i^{-1}$.
Since $2g_i^{\pm1}=t_{g_i}\pm w_i$, the $w_i$ generate $H$
over $R$. Use $w_jw_i=-w_iw_j+\langle w_i,w_j\rangle$
to order words, and replace each square by a scalar in $R$.
Induction on length and then on the number of inversions shows
that the increasing squarefree words, including $1$, span.

Let $h$ commute with $\mx$. Its fixed part is central. Its skew
part $v=(h-h^*)/2$ commutes with $u$, so $uv$ is fixed and hence
central. For every skew $w$ this gives
\begin{equation}\label{eq:pairing}
 \langle u,w\rangle v=u\langle v,w\rangle ,
\end{equation}
since the difference is $wuv-uvw$. Localize at a maximal ideal
$\mathfrak m$ of $R$. If some $\langle u,w\rangle$ is outside
$\mathfrak m$, equation~\eqref{eq:pairing} gives
$v\in R_{\mathfrak m}u$. Hence $h\in R_{\mathfrak m}[\mx]$.

Suppose now that all these pairings lie in $\mathfrak m$.
The involution descends to $\bar H=H/\mathfrak m H$ since it
fixes $R$ pointwise. Using the same letters for images, we have
\[
 u^2=0,\qquad uz=z^*u\quad(z\in\bar H).
\]
The first identity follows by taking $w=u$. For the second,
decompose a lift of $z$ into a central fixed part and a skew
part, which anticommutes with $u$ in the fiber.
Thus $uzu=0$ for all $z$, and the two-sided ideal $J=\bar H u\bar H$
has square zero. Modulo $J$, the image of $\mx=(t_\mu+u)/2$
is scalar. As $\mu$ normally generates the group, every group
element is scalar modulo $J$. In $\bar H$ any two elements of
this form commute, since products of two elements of $J$ vanish.
The group image therefore factors through its abelianization,
which is cyclic with generator the class of $\mu$. Hence $\bar H$
is spanned by $1,\mx$ over the residue field, using
$\mx^2-t_\mu \mx+1=0$. Nakayama's lemma applied to the finite module
$(H/R[\mx])_{\mathfrak m}$ now gives $H_{\mathfrak m}=R_{\mathfrak m}[\mx]$.

The class of $h$ in $H/R[\mx]$ thus vanishes at every maximal ideal
of $R$, so it vanishes globally. The reverse inclusion follows
from centrality of $R$. The quadratic relation gives
$R[\mx]=R+Ru$.

Assume that the abelianization is infinite cyclic, and let
$c\in R$ satisfy $cu=0$. At a maximal ideal of the first kind
$c\langle u,w\rangle=0$ gives $c/1=0$.
The abelianization map $H\to\CC[t^{\pm1}]$ sending $\mx$ to $t$
kills $c$, since $t-t^{-1}$ is a nonzero divisor there.
At a maximal ideal of the second kind $H_{\mathfrak m}$ is
commutative, as we just proved. Thus $H\to H_{\mathfrak m}$
factors through this same abelianization, so $c/1=0$ there too.
It follows that $c=0$, proving injectivity of $c\mapsto cu$.
The fixed and skew subspaces intersect trivially.

For a knot in $S^3$, meridional filling gives normal generation
and linking number identifies the abelianization with $\ZZ$.
Since the longitude commutes with the meridian, the direct sum
description applies to its image $\my$. Taking the skew part gives
\eqref{eq:bh}. Squaring and using
$(g-g^{-1})^2=t_g^2-4$ yields~\eqref{eq:quotient}.
\end{proof}

The trace identity has a useful matrix interpretation. For a
representation $\rho$ put
\[
 U=\rho(\mu)-\tfrac12t_\mu I_2,\qquad
 V=\rho(\ell)-\tfrac12t_\ell I_2 ,
\]
where trace functions are evaluated at $\rho$. Then
$V=b_K U$ by~\eqref{eq:bh}. In particular
\[
 (t_\ell^2-4)\,U\otimes U=(t_\mu^2-4)\,V\otimes V .
\]
The scalar $b_K$ is defined even where $U$ is zero or nilpotent.
For example, suppose in a common triangular basis that
\[
 \rho(\mu)=\epsilon\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 \rho(\ell)=\delta\begin{pmatrix}1&t\\0&1\end{pmatrix}
 \qquad(\epsilon,\delta\in\{1,-1\},\ t\in\CC).
\]
Then $b_K(\rho)=\delta t/\epsilon$. Thus $b_K$ records the
off-diagonal longitude parameter at a noncentral meridian
with repeated eigenvalue. On the abelian family it is identically
zero, by abelianizing~\eqref{eq:bh} and using $\ell\in\pi_K'$.

\subsection{Poles above missing boundary values}\label{sec:poles}

On the line of Corollary~\ref{cor:line} the only point
of $\mathcal H_0(1-X-Y)$ is $(-1,2)$, since $X=1$ gives $Y=0$
outside the torus. Theorem~\ref{thm:actual} realizes all other
torus points of this line on a single knot.

Missing values impose a topological restriction. We give the
argument in eigenvalue coordinates. It also distinguishes
nonattainment from the notion of a hole in~\cite[p.~758]{CL},
which requires a sequence of representations with a divergent
trace. Tillmann~\cite[Theorem~A]{Tillmann00} found holes
for the Kinoshita--Terasaka knot, also discussed
in~\cite[Section~3.3]{Tillmann04}. Here we show that every missing
value at a repeated meridian eigenvalue with longitude eigenvalue
different from both signs is a hole in this sense.

Define the regular function
\[
 F_K=(t_\ell-2)b_K^2,\qquad
 (t_\ell-2)(t_\ell^2-4)=(t_\mu^2-4)F_K
\]
on the character scheme by~\eqref{eq:quotient}.

There is also an elementary explanation for divisibility with
the extra factor $t_\ell-2$ on the reduced character variety.
The tensor identity of Section~\ref{sec:bh} follows directly
from commutativity of the traceless matrices $U,V$. If $U\ne0$,
its traceless centralizer is its span, as is seen in Jordan form,
and $4U^2=(t_\mu^2-4)I_2$, with the analogous identity for $V$.
If $U=0$ both sides vanish. Express $\ell$ as a product of $k$
conjugates of $\mu^{\pm1}$. The exponent sum is zero, so $k$
is even. Expand the trace using
$\rho(\mu^{\pm1})=(t_\mu/2)I_2\pm U$.
The terms linear in $U$ vanish and $2(t_\mu/2)^k-2$ is divisible
by $t_\mu^2-4$. In each term of degree at least two, regard the
trace as bilinear in two chosen copies of $U$, keeping the
conjugating matrices and the other entries fixed. After
multiplication by $t_\ell^2-4$, the tensor identity replaces
these copies by $V$ and extracts $t_\mu^2-4$. The remaining
traces are regular and invariant. Theorem~\ref{thm:centralizer}
gives the stronger square identity without the extra factor.

Given a curve component of $A_K=0$, a \emph{generic realization}
will mean a representation over a finite extension of its function
field with a common boundary eigenline of eigenvalues $M,L$.
We evaluate $b_K$ and $F_K$ on this representation and take orders
on the smooth projective model of the extension.

\begin{proposition}\label{prop:surface}
Suppose $A_K(\epsilon,c)=0$ with $\epsilon=\pm1$ and
$c\in\T$, $c^2\ne1$. On each local branch at $(\epsilon,c)$,
for any generic realization and any point $p$ above that branch,
put $e=\ord_p(M-\epsilon)$. Then $e>0$ and
\begin{equation}\label{eq:pole}
 \ord_p b_K=-e,\qquad \ord_p F_K=-2e.
\end{equation}
There is a finite set $W_K\subset\pi_K$, independent of the branch
and the realization, such that for each such $p$ some $\gamma\in W_K$ satisfies
$\ord_p t_\gamma\le -2e$. Along each branch a sequence of
representations approaches the given boundary values with a fixed
word trace diverging in absolute value. The exterior of $K$
contains a closed essential surface. In particular this last
conclusion holds whenever~\eqref{eq:knot} holds and
$\mathcal H_n(B)\ne\varnothing$.
\end{proposition}
\begin{proof}
Fix a local branch through the point and the irreducible curve
component containing it. Its generic eigenvalue
pair $(M,L)$ is realized over a finite extension of its function
field. Indeed, the incidence variety of representations with a
common boundary eigenline dominates the component by
Section~\ref{sec:manifolds}. A closed point of the generic fiber
has finite residue degree. On the smooth projective curve of this
extension choose a point $p$ over the point of the normalization
corresponding to our branch, and
write $\rho$ for the resulting generic representation.

The line $M=\epsilon$ is not a component by
Section~\ref{sec:actual}, so $e$ is finite and positive. Acting
on the common eigenline in~\eqref{eq:bh} gives
\begin{equation}\label{eq:eigenquot}
 b_K=\frac{L-L^{-1}}{M-M^{-1}} .
\end{equation}
The numerator is a unit at $p$ and
$M-M^{-1}=(M-\epsilon)(M+\epsilon)/M$ has order $e$.
Also $t_\ell-2=(L-1)^2/L$ is a unit. This proves~\eqref{eq:pole}
for every choice of realization, including ramified extensions.
In particular the two functions descend to the function field of
the boundary curve by~\eqref{eq:eigenquot}.

Since $F_K$ is fixed by $*$, it is a finite linear combination
$\sum_{\gamma\in W_K} c_\gamma t_\gamma$, $c_\gamma\in\CC$.
Indeed we may symmetrize any group algebra representative of
$F_K$. Fix such an expression once for $K$. If every trace in it
had order greater than $-2e$, the same would hold for $F_K$.
On the other hand all peripheral traces
$M^iL^j+M^{-i}L^{-j}$, $i,j\in\ZZ$, are regular at $p$.

Approach $p$ through points where the generator matrices
and the common eigenline specialize and $M^2\ne1$. Their evaluations are representations,
with the indicated boundary eigenvalues, and the trace with a
pole diverges. The Zariski closure of the character image is thus an
irreducible affine curve. The induced map between the smooth
projective models sends $p$ to an ideal point, a point outside
the normalization of the affine curve. Indeed, the trace with
a pole at $p$ is the pullback of a regular function on the affine
curve, so its pole lies over a point at infinity. All peripheral traces remain regular downstairs
because a pole would pull back to a pole. The knot exterior is
compact, orientable and irreducible with one torus boundary.
The ideal point theorem of Culler and Shalen~\cite{CS}, in the
form of~\cite[Theorem~1.1(1)]{Chesebro}, gives a closed essential
surface, that is, an incompressible surface with no sphere or
boundary-parallel component.
\end{proof}

\subsection{Counting the missing values}\label{sec:holes}

\begin{proof}[Proof of Theorem~\ref{thm:holes}]
We first count the fibers with multiplicity. To count distinct
points we must also control the ramification in these fibers as
$n$ varies.

If $B$ is a unit the count is identically zero. Otherwise, for
each irreducible factor $P$ take the smooth projective model $D$
of genus $g(D)$. Write $x,y$ for the coordinate functions and $S$ for
the union of their zeros and poles. The function $f_n=xy^n$ is
constant for at most one $n$, since two such integers would force
both coordinates to be constant. The degree of a function is the total order of its poles,
which equals the total order of its zeros for a nonzero function.
Thus
\[
 \deg f_n=\frac12\sum_{p\in S}\bigl|\ord_p x+n\ord_p y\bigr|,
 \qquad
 \bigl|\deg f_n-|n|\deg y\bigr|\le\deg x .
\]
For a nonconstant $y$, set $Y$ equal to a general value and
remove the lowest power of $X$ from $P$. The resulting polynomial
has degree $\mathrm{width}_X(P)$ and nonzero constant term.
Its roots count the general fiber, so $\deg y=\mathrm{width}_X(P)$.
Both sides vanish on a horizontal component.

For nonconstant $f_n$ its fibers over $1$ and $-1$ have total
multiplicity $2\deg f_n$. At each point in these fibers the excess
over one is the order of vanishing of $d\log f_n=df_n/f_n$.
This nonzero differential has at most simple poles, all in $S$.
Since a nonzero meromorphic differential has divisor of degree
$2g(D)-2$, its zeros have total order at most $2g(D)-2+\#S$.
After counting each point once, discard $S$ and the preimages of the
singular points of $B=0$ and of $\{\pm1\}^2$. This changes the count
by a bounded amount. The remaining points on all the models map
bijectively to the points of $\mathcal H_n(B)$ smooth on $B=0$,
since $xy^n=\pm1$ with $y=\pm1$ forces $x=\pm1$. Adding back the finitely
many possible singular points and using additivity of Newton widths
proves the estimate.

The degree formula
shows that $\deg f_n-|n|\deg y$ is eventually constant in each
direction. We show that for all sufficiently large $|n|$, any
ramification over $\{\pm1\}$ occurs in a fixed finite set.
If $y$ is constant, $d\log f_n=d\log x$ and this is immediate.
Otherwise, away from $S$ and the zeros of $d\log y$, a ramified
point $p$ in these fibers satisfies
\[
 R(p)=n,\qquad R=-\frac{d\log x}{d\log y}.
\]
A constant $R$ accounts for at most one integer. Suppose $R$ is
nonconstant. Then $x$ and $y$ are algebraic over $\CC(R)$.
Choose a nonzero relation in $\CC[U,V]$ for each of the pairs
$(R,x)$ and $(R,y)$. Let $\mathbf t=(t_1,\ldots,t_s)$ be a
transcendence basis over $\QQ$ of the field generated by their
finitely many coefficients. By transitivity of algebraicity we can choose nonzero
polynomials in $\ZZ[\mathbf T,U,V]$ vanishing at
$(\mathbf t,R,x)$ and $(\mathbf t,R,y)$, respectively.
For all but finitely many $n$, setting $U=n$ leaves nonzero
polynomials of total degree at most a fixed $D_0$ in $(\mathbf T,V)$
with integer coefficients of size $O((2+|n|)^c)$ for a fixed $c$.

Write $x_0=x(p)$ and $y_0=y(p)$. We first show that $x_0,y_0$
are algebraic over $\QQ$ for large $|n|$, even when $B$ has
transcendental coefficients. Both are algebraic over $\QQ(\mathbf t)$.
If $x_0$ were transcendental over $\QQ$, exchange one element $t_j$
of the basis for $x_0$, so $x_0$ is transcendental over
$F=\QQ(t_i:i\ne j)$. The first specialized relation, read as a
polynomial in $t_j$, is nonzero by this independence. Thus
$[F(x_0,t_j):F(x_0)]\le D_0$. The second bounds the degree of $y_0$
over $F(x_0,t_j)$ by $D_0$. But $x_0=\pm y_0^{-n}$ implies
\[
 |n|=[F(y_0):F(x_0)]\le D_0^2 .
\]
Indeed $y_0$ is transcendental over $F$, and the rational
function $Y\mapsto\pm Y^{-n}$ has degree $|n|$.
Thus for $|n|>D_0^2$ the number $x_0$ is algebraic over $\QQ$,
as is $y_0$ by $y_0^n=\pm x_0^{-1}$.

As $\mathbf t$ is algebraically independent over $\Qbar$, each
coefficient in $\mathbf T$ of a specialized relation vanishes at
the corresponding $x_0$ or $y_0$. Taking one nonzero coefficient
polynomial in $V$ gives integer equations of bounded degree with the
same size bound. Thus $y_0$ has bounded degree over $\QQ$, and the
height of $x_0$ admits a logarithmic bound. For an algebraic number $\alpha$ of degree $d$ with conjugates
$\alpha_i$ and primitive minimal polynomial of positive leading
coefficient $a$, we use the absolute logarithmic height~\cite[Propositions~1.6.5--1.6.6]{BG}
\[
 h(\alpha)=\frac{1}{d}\biggl(\log a+
     \sum_{i=1}^d\log\max(1,|\alpha_i|)\biggr).
\]
For $x_0$, the integer $a$ divides the leading coefficient of
the chosen equation by Gauss's lemma. If $H$ is the largest
absolute coefficient of that equation, the Cauchy bound gives
$|\alpha_i|\le 1+H$ for every conjugate of $x_0$.
Thus $h(x_0)\le2\log(1+H)=O(\log(2+|n|))$. Since $y(p)^n=\pm x(p)^{-1}$,
\[
 h(y(p))=\frac{h(x(p))}{|n|}\qquad(n\ne0).
\]
Northcott's theorem~\cite[Theorem~1.6.8]{BG} leaves finitely many values of $y(p)$.
Each has finite fiber, and each $p$ determines $n=R(p)$.

It remains to count corrections at finitely many fixed points.
At $p\in S$, the necessary equality $\ord_p x+n\ord_p y=0$ holds
for at most one $n$. Elsewhere $x(p)y(p)^n=\pm1$ is periodic in
$n$ if $y(p)$ is a root of unity and holds at most once otherwise.
When it holds, the multiplicity is
$1+\ord_p(d\log x+n\,d\log y)$, constant apart from at most one
cancellation of leading terms. These observations also apply to the
branches above singular points and the four sign pairs. Removing
duplicates and excluding the sign pairs thus give eventually periodic
corrections, as claimed.
\end{proof}

\subsection{Regularity of the deformed restriction map}\label{sec:cubic}

\begin{proof}[Proof of Theorem~\ref{thm:cubic}]
With the notation of the theorem, $\my=a+bu$,
$\my^{-1}=a-bu$ and $u^2=D$. Hence
\[
 a^2-Db^2=1,\qquad
 t_{\mu\ell}=\mx\my+\mx^{-1}\my^{-1}=Ta+Db .
\]
We carry out the substitution in a universal ring first.
Take $T,a,b$ as indeterminates and put
\[
 \mathcal U=\CC[T,a,b]/(a^2-(T^2-4)b^2-1),\qquad D=T^2-4 .
\]
In this ring the triple
$(x_0,y_0,z_0)=(-T,-2a,-Ta-Db)$ satisfies the equation of
$\mathcal X_{0,0}$, as one sees by substitution. The three
expressions occurring in the numerators of~\eqref{eq:dunkl}
become
\[
 \begin{aligned}
 x_0^2y_0+x_0z_0-2y_0&=-D(a-Tb),\\
 2z_0+x_0y_0&=-2Db,\\
 -x_0z_0-2y_0&=-D(a+Tb).
 \end{aligned}
\]
Thus over $\mathcal U[D^{-1}]$ the map is~\eqref{eq:deformed},
whose coordinates already belong to $\mathcal U$ with the
parameters adjoined as Laurent variables.

For a direct check of the target equation put
$P=t_2+t_2^{-1}$ and $Q=sT+2r$. Then~\eqref{eq:deformed} gives
\[
 y=-Pa-Qb,\qquad 2z-Ty=-Qa-DPb .
\]
Consequently
\[
 (2z-Ty)^2-Dy^2
   =(Q^2-DP^2)(a^2-Db^2)
   =4(4+r^2+s^2+rsT-T^2),
\]
where $P^2=s^2+4$. Expanding the left side and using $x=-T$
gives~\eqref{eq:affcubic}.

The ring $\mathcal U$ is free with basis $1,a$ over $\CC[T,b]$.
In particular $D$ is a nonzero divisor there. On the inverse
image in $\operatorname{Spec}\mathcal U$ of any open set where
the rational map is regular, its pullback agrees with
\eqref{eq:deformed}, since equality can be checked after
inverting $D$ in each local ring. This also applies with
Laurent parameters or after fixing their values.

Now specialize $\mathcal U\to H^+[\pi_K]$ by the three trace
algebra elements in Theorem~\ref{thm:cubic}. The two identities
at the start of the proof show that the map to $\mathcal X_{0,0}$
is boundary restriction. Pullback gives the asserted extension,
without cancelling $D$ in $H^+[\pi_K]$. At $t_1=t_2=1$ both
$r$ and $s$ vanish and the coordinates reduce to $x_0,y_0,z_0$.
\end{proof}

The poles in Proposition~\ref{prop:surface} determine exactly
when regularity fails on the boundary curve itself.

\begin{corollary}\label{cor:boundarycubic}
Let $K$ be any knot with $A_K(\epsilon,c)=0$ for some
$\epsilon=\pm1$ and $c\in\T$ with $c^2\ne1$. On the reduced
curve $A_K(M,L)=0$ in $(\T)^2$, compose
\[
 (M,L)\longmapsto
 (-M-M^{-1},-L-L^{-1},-ML-M^{-1}L^{-1})
\]
with~\eqref{eq:dunkl} where $M^2\ne1$. This map extends
regularly to the normalization of the curve if and only if
$t_1,t_2\in\{1,-1\}$. In that case it is regular on the curve
itself.
\end{corollary}
\begin{proof}
The meridian sign change in the proof of Corollary~\ref{cor:line}
gives points $(\eta,c)$ for both $\eta=1,-1$. Near a branch
over either point write $T=M+M^{-1}$, $a=(L+L^{-1})/2$ and
$b_\partial=(L-L^{-1})/(M-M^{-1})$. By~\eqref{eq:eigenquot}
and~\eqref{eq:deformed} the second coordinate is
\[
 y=-(t_2+t_2^{-1})a-(r+sT/2)b_\partial .
\]
Here $b_\partial$ has a pole, whereas $a$ is regular and
$T-2\eta=(M-\eta)^2/M$. Regularity therefore requires
$r+\eta s=0$ for both signs. Hence $r=s=0$, equivalently
$t_1,t_2\in\{1,-1\}$. Conversely, in this case
\eqref{eq:dunkl} reduces to $(x_0,t_2y_0,t_2z_0)$.
\end{proof}

For the knots of Corollary~\ref{cor:line} take
$L=1+\eta M$ with local parameter $w=M-\eta$ at $(\eta,2)$.
On this line the functions in~\eqref{eq:pole} have expansions
\[
 b_K=\frac{3}{4w}+O(1),\qquad
 F_K=\frac{9}{32w^2}+O(w^{-1}).
\]
Thus $y=-3(r+\eta s)/(4w)+O(1)$.
Theorem~\ref{thm:cubic} gives a regular map on the character
scheme for every parameter pair, even when this pole prevents
extension on the normalized boundary curve.

\section{Prescribing the meridional specialization}\label{sec:prescribe}

Take $X=M$ and $Y=L$. To control multiplicities after reduction
we need solutions with distinct projected tangents. To realize
the entire curve by Theorem~\ref{thm:knot} we must also exclude
the lines $X=\pm1$. We will exclude all vertical components.

\subsection{Encoding algebraic numbers by monomial equations}

Use the data $c_i,m_i$ of Theorem~\ref{thm:prescribe}.
Group the coordinates of $z$ into pairs $(x,x^*)$ of independent
variables. We choose the initial points on the \emph{pair locus}
defined by $x+x^*=1$ for all pairs. For $U,V,U+V\ne0$, setting
$p=U/(U+V)$ gives $p^*(U/p)=V$ and $U/p=U+V$. Thus a monomial
relation encodes addition. A cycle of additions will control
the orders of all the partial sums.

Choose $a_i\in\Qbar$ with $a_i(1-a_i)=c_i$. Let $F\in\ZZ[A]$
be the product of the distinct primitive minimal polynomials of
the $a_i$, each with positive leading coefficient. Set $n=\deg F$.
By Gauss's lemma $F$ is primitive. Write $F=\sum_{j=0}^n f_j A^j$
and choose integers $g_j$ with $\sum_{j=0}^n f_jg_{n-j}=1$.
For $G=\sum_{j=0}^n g_j A^j+kA^{n+1}$ the coefficient of $A^n$
in $FG$ is $1$. Choose $k\in\ZZ$ with $G(a_i)\ne0$ for every $i$,
possible since all $a_i$ are nonzero.

Expand $FG$ as a list of signed powers, repeating each power
according to the absolute value of its coefficient. Prepend $-1$
and append $1$. Denote the resulting list by
$\sigma_j A^{e_j}$, $1\le j\le N$, with $\sigma_j=\pm1$ and
$e_j\ge0$. Their sum is $FG$ and the positive exponent $n$
occurs exactly once. This prevents cancellation
when the coefficients change in Proposition~\ref{prop:finite}.

Start with pairs for $a,b,p_1,\ldots,p_N$. Define
$U_0=b$ and $U_j=U_{j-1}/p_j$ for $1\le j\le N$. For a root of
unity $\eta$ to be chosen, impose
\begin{equation}\label{eq:cycle}
 p_j^*U_j=\sigma_j a^{e_j}\quad(1\le j\le N),\qquad
 U_N/b=1,\qquad \prod_{j=0}^{N-1}U_j=\eta .
\end{equation}

\begin{lemma}\label{lem:cycle}
One can choose a single $\eta$ such that, for every $i$, the
system~\eqref{eq:cycle} has a solution on the pair locus with
$a=a_i$ at which its differential on that locus is invertible.
\end{lemma}
\begin{proof}
On the pair locus, $U_j=U_{j-1}+\sigma_j a^{e_j}$.
Thus $U_N-b=(FG)(a)$. At $a=a_i$ the product of the first $N$
partial sums $U_0,\ldots,U_{N-1}$ is a monic polynomial in $b$
of degree $N$. Choose $\eta$ outside the finite union of the
critical values of these polynomials. For each $i$ choose one
preimage $b_i$ of $\eta$. All $U_j$ are nonzero, including
$U_N=b_i$. Also $U_1=b_i-1$ gives $b_i\ne1$.
The ratios $p_j=U_{j-1}/U_j$ avoid $0$ and $1$ since consecutive
partial sums differ by a nonzero term. Finally $a_i\ne0,1$
since $c_i\ne0$.

With the preceding variables fixed, the derivative of
$(1-p_j)U_j$ with respect to $p_j$ is $-U_{j-1}/p_j^2$.
Eliminating the $p_j$ in order leaves the equations
$(FG)(a)/b=0$ and the product equation. The former has
nonzero $a$-derivative at the solution and zero $b$-derivative.
The latter has nonzero $b$-derivative by the choice of $\eta$.
This proves invertibility.
\end{proof}

We call~\eqref{eq:cycle} primary equations. We also record
$b^*/U_1=-1$ as an auxiliary equation. Throughout the construction
we turn a monomial equation $z^\beta=\zeta$ with a root of unity
$\zeta$ of order $k$ into $z^{k\beta}=1$. This preserves the chosen
solutions and multiplies the logarithmic differential there by
$k$. At other points we will only infer constancy or vanishing
of orders for the original monomial.

To distinguish several solutions over one target, add a pair
$(v,v^*)$ with primary equation $(vv^*)^d=1$, where
$d=\max_i m_i$. There are $2d$ distinct possible values of $v$
on the pair locus, since $1/4$ is the only finite critical value
of $v(1-v)$ and is not a root of unity. For each $i$ select
$m_i$ of these values for which the numbers
\begin{equation}\label{eq:tags}
 \left(\frac{v-2}{v-1}\right)^2
\end{equation}
are distinct. This is possible since every fiber of this rational
function has at most two elements. We next explain how this
quantity enters the slope.

For each $x$ in the list $a,b,p_1,\ldots,p_N,v$, add pairs
for $r_x,s_x$. Use the primary and auxiliary equations
\begin{align}
 x r_x=1,\qquad x^*s_x=1
   &\qquad\text{(primary)},\label{eq:recip}\\
 x r_x^*/x^*=-1,\qquad x^*s_x^*/x=-1
   &\qquad\text{(auxiliary)}.\label{eq:auxrecip}
\end{align}
At each selected solution the six coordinates have product one,
as $r_x^*=-x^*/x$ and $s_x^*=-x/x^*$.
Finally add a pair for $a'$ with primary equation $a'/a=1$
and auxiliary equation $(a')^*/a^*=1$. The resulting tuple,
denoted $z(i,v)$, has product $c_i$. Let $w$ be the all-ones
vector with the two entries at $r_a,s_a$ increased to $2$.
We include $z^w=1$ as a final auxiliary equation, since
$c_i r_a s_a=1$ at $z(i,v)$.

There are now $q=3(N+3)+1$ pairs, and $m=2q$ coordinates.
Let $B_0\in\ZZ^{m\times q}$ have as columns the exponent vectors
of the primary equations after clearing roots of unity. There is
one primary equation per pair. Their differentials on the pair
locus are independent by Lemma~\ref{lem:cycle}, the simplicity
of the choices of $v$, and the successive nonzero pivots in
\eqref{eq:recip} and $a'/a=1$.

\subsection{A positive symmetric matrix and distinct tangents}

Let $\mathcal B$ be the indexed list of all primary and auxiliary
exponent vectors after clearing roots of unity. Let $S$ be the
permutation matrix swapping the two coordinates in each pair.
For parameters $h=(h_\beta)_{\beta\in\mathcal B}$ put
\begin{equation}\label{eq:gram}
 C=S+\sum_{\beta\in\mathcal B} h_\beta\beta\beta^{\mathsf T}.
\end{equation}
When the parameters are even integers, $C$ has even diagonal.
Each selected tuple satisfies $z^{C_k}=(Sz)_k=1-z_k$,
where $C_k$ is row $k$. Thus it solves the unweighted equations
at $X=1$. We use complex parameters only to test polynomial
conditions on matrices, and choose integer exponents at the end.

For any selected tuple $z$, define
\[
 D=\operatorname{diag}\left(\frac{z_k}{1-z_k}\right)_{k=1}^m+S,
 \qquad J=D+\sum_{\beta\in\mathcal B} h_\beta\beta\beta^{\mathsf T}.
\]
Writing $d\log u=du/u$ and taking the differentials of the vertex
equations gives $J\,d\log z=-\one\,d\log X$. When $J$ is invertible,
the implicit function theorem gives $z(X)$ near $1$. Its product
$Y(X)$ has logarithmic slope
\begin{equation}\label{eq:logslope}
 \left.\frac{d\log Y}{d\log X}\right|_{X=1}
 =-\one^{\mathsf T}J^{-1}\one .
\end{equation}

\begin{lemma}\label{lem:slopes}
There is a nonempty Zariski open set of parameters on which
all the matrices $J$ are invertible and the quantities
\eqref{eq:logslope} are pairwise distinct for each fixed $i$.
\end{lemma}
\begin{proof}
Temporarily set the auxiliary parameters to zero. Write $H$ for
the diagonal matrix of nonzero primary parameters in the column
order of $B_0$. Thus $J=D+B_0HB_0^{\mathsf T}$. On the pair
$(x,x^*)$ the block of $D$ and a vector spanning its kernel are
\[
 \begin{pmatrix}x/x^*&1\\1&x^*/x\end{pmatrix},
 \qquad (1,-x/x^*)^{\mathsf T}.
\]
Extend each vector by zeros and assemble them as columns of $T$.
They span $\ker D$, the tangent space of the pair locus in
logarithmic coordinates. Independence of the primary differentials
says precisely that $B_0^{\mathsf T}T$ is invertible.
If $Ju=0$, multiplication by $T^{\mathsf T}$ gives
$(T^{\mathsf T}B_0)HB_0^{\mathsf T}u=0$.
Hence $B_0^{\mathsf T}u=0$ and $Du=0$. Writing $u=Tt$ gives
$t=0$, as required.

Put $u=J^{-1}\one$ and define $\gamma$ by
$(T^{\mathsf T}B_0)\gamma=T^{\mathsf T}\one$. Then
\[
 B_0^{\mathsf T}u=H^{-1}\gamma,\qquad Du=\one-B_0\gamma,
 \qquad
 -\one^{\mathsf T}u=-u^{\mathsf T}Du-\gamma^{\mathsf T}H^{-1}\gamma .
\]
As $H$ varies, $\gamma$ and $Du$ are fixed. Differences of the
vectors $u$ lie in $\ker D$, so $u^{\mathsf T}Du$ is fixed as well.
Among the primary equations, only $v r_v=1$ uses the pair for
$r_v$. The corresponding row of the equation for $\gamma$
therefore gives the entry
\[
 \gamma_{v r_v}=1-\frac{r_v}{1-r_v}=\frac{v-2}{v-1}.
\]
If $h_*$ denotes the parameter for $v r_v=1$ and we vary it
alone, the slope has the form $\mathrm{const}-\gamma_{v r_v}^2/h_*$.
By~\eqref{eq:tags} any two slopes at the same target coincide
for at most one value of this parameter. Avoiding finitely many
values suffices. The conditions are open since the determinants
are polynomial and the slopes are rational where defined.
\end{proof}

For example, take $c_1=-2$, $m_1=2$, $a_1=2$,
$F=A-2$, $G=1$ and the list $-1,-1,a,-1,1$.
The partial sums at $a=2$ are $b,b-1,b-2,b,b-1,b$.
The product $b^2(b-1)^2(b-2)$ has all its critical points
in $[0,2]$ by Rolle's theorem, so $\eta=1$ is a regular value.
Take $v_\pm=(1\pm\sqrt5)/2$. Both have $v_\pm(1-v_\pm)=-1$
and the two squares in~\eqref{eq:tags} are $(3\mp\sqrt5)/2$.
With auxiliary parameters zero and primary parameters all $2$,
exchanging $v,v^*$ and their reciprocal pairs preserves $J$ up
to simultaneous permutation of rows and columns. Thus the slopes
agree. Raising just the parameter for $v r_v=1$ to $4$ makes
the difference of logarithmic slopes, in the order $+,-$,
equal to $-\sqrt5/4$. The ordinary derivatives then differ by
$\sqrt5/2$. This example tests separation before we impose
positivity.

For $I\subseteq\{1,\ldots,m\}$, let $C_{II}$ denote the principal
submatrix on $I$ and $\beta_I$ the restriction of a column to $I$.

\begin{lemma}\label{lem:rank}
The parameters in Lemma~\ref{lem:slopes} can be chosen to be
positive even integers such that $C$ is entrywise positive and
for every $I$ and every diagonal matrix $E$ on $I$ with entries
in $\{0,1\}$,
\begin{equation}\label{eq:rank}
 \ker(C_{II}-E)=\ker(S_{II}-E)\cap
   \bigcap_{\beta\in\mathcal B}\ker(\beta_I^{\mathsf T}).
\end{equation}
\end{lemma}
\begin{proof}
The right side is always contained in the left, so equality is
an open rank condition. Set every parameter to $\sqrt{-1}$.
For $u\in\ker(C_{II}-E)$, the
imaginary part of $u^\dagger(C_{II}-E)u$ is
$\sum_\beta|\beta_I^{\mathsf T}u|^2$, where the dagger denotes
conjugate transpose. This sum vanishes, giving every condition
on the right.

There are only finitely many choices of $I,E$. By irreducibility
of affine space these open sets and the one in
Lemma~\ref{lem:slopes} contain a common nonempty principal open
set, say $P(h)\ne0$. Choose all parameters except $h_w$ to be
positive even integers so that $P$ remains a nonzero polynomial
in $h_w$. This is possible since a product of infinite subsets
of the affine line is Zariski dense, by induction on the number
of variables. Every entry of $ww^{\mathsf T}$ is positive.
Thus taking $h_w$ sufficiently large and even away from the
finitely many roots gives the assertion.
\end{proof}

\subsection{Excluding vertical components}

Fix $C$ as in Lemma~\ref{lem:rank}. We use~\eqref{eq:rank} to control both limits of roots and
algebraic families of solutions. For $\alpha\in\mathbb R^m$ give the monomial $z^\beta$
order $\omega(z^\beta)=\beta^{\mathsf T}\alpha$.

\begin{lemma}\label{lem:orders}
Suppose that
\begin{equation}\label{eq:orders}
 (C\alpha)_k=\min(0,\alpha_k)\qquad\text{whenever }\alpha_k\ne0 .
\end{equation}
Then $\beta^{\mathsf T}\alpha=0$ for every $\beta\in\mathcal B$.
If either $\sum_k\alpha_k=0$ or $\omega(a)=\omega(a^*)=0$,
then $\alpha=0$.
\end{lemma}
\begin{proof}
Take $I=\{k:\alpha_k\ne0\}$ and $E_{kk}=1$ for $\alpha_k<0$,
$E_{kk}=0$ otherwise on $I$. By~\eqref{eq:orders},
$(C_{II}-E)\alpha_I=0$. Equation~\eqref{eq:rank} gives the
first assertion and $(S\alpha)_k=\min(0,\alpha_k)$ on $I$.
Consequently in each pair both orders vanish, one is positive
and the other zero, or both are equal and negative.

If the orders of $x,x^*$ are $u,t$, the orders of
$x,x^*,r_x,r_x^*,s_x,s_x^*$ are
\[
 u,\quad t,\quad -u,\quad t-u,\quad -t,\quad u-t
\]
by~\eqref{eq:recip} and~\eqref{eq:auxrecip}. They sum to zero.
Thus if $\sum_k\alpha_k=0$, the two orders in the extra pair
for $a'$ sum to zero. The pair alternatives force each to vanish,
and the two equations for this pair give $\omega(a)=\omega(a^*)=0$.

Assume now just that these last two orders vanish. Put
$k_j=\omega(U_j)$ for $0\le j\le N$. From~\eqref{eq:cycle},
\[
 k_N=k_0,\qquad \sum_{j=0}^{N-1} k_j=0,\qquad
 (\omega(p_j),\omega(p_j^*))=(k_{j-1}-k_j,-k_j)
 \quad (1\le j\le N).
\]
If $k_j<0$, the second entry is positive, so $k_{j-1}=k_j$.
Going backwards around the cycle would make every order $k_j$
negative. Hence they are all nonnegative and their sum forces
them all to vanish. The equation for $b^*/U_1$ now gives
$\omega(b^*)=0$. The orders of $v,v^*$ sum to zero and therefore
both vanish. The formulas for the six orders and the equations
for the extra pair account for the remaining coordinates.
\end{proof}

\begin{proposition}\label{prop:finite}
For the matrix of Lemma~\ref{lem:rank} every torus point of the
full unweighted resultant curve lifts. Each fiber of its projection
to $X\in\T$ is finite, as is the set of vertex solutions over
that $X$.
\end{proposition}
\begin{proof}
Fix a torus point $(X_0,Y_0)$ of the resultant. By
Lemma~\ref{lem:incidence} approximate its coefficient tuple by
systems with common torus roots $z^{(j)}$. All limiting
coefficients are nonzero. If the roots do not lie in a compact
subset of the torus, we can arrange, after passing to a subsequence,
\[
 R_j=\max_k\bigl|\log|z_k^{(j)}|\bigr|\longrightarrow\infty,
 \qquad
 \frac{-\log|z_k^{(j)}|}{R_j}\longrightarrow\alpha_k .
\]
Indeed, the normalized vectors lie in a compact cube, and $\max_k|\alpha_k|=1$. In each equation the
minimum order must occur at least twice. Otherwise the ratios
of all other terms to the unique term of minimum order would
tend to zero. Row zero gives $\sum_k\alpha_k=0$, and in row $k$
the three orders are $0,\alpha_k,(C\alpha)_k$.
If $\alpha_k\ne0$ this gives~\eqref{eq:orders}.
Lemma~\ref{lem:orders} contradicts $\max_k|\alpha_k|=1$.
A convergent subsequence in the torus now gives a lift.

Suppose next that the vertex equations at some $X_0\in\T$ have
infinitely many torus solutions. Their algebraic set then contains
an irreducible curve, by cutting a positive-dimensional component
down to dimension one. Regard the coordinates as rational functions
on its smooth projective model. At every point, their orders satisfy
\eqref{eq:orders} since $X_0$ is a nonzero constant.
By Lemma~\ref{lem:orders} every recorded monomial has zero divisor,
so is a nonzero constant. This holds also before clearing roots
of unity, since a function with constant nonzero power is constant.

By~\eqref{eq:gram} the equations on each pair now have the form
\[
 x+\kappa x^*=1,\qquad x^*+\kappa' x=1
 \qquad(\kappa,\kappa'\in\T).
\]
Either both coordinates are constant, or the equations are
dependent and $\kappa=\kappa'=1$. In particular $a$ must be
nonconstant. Otherwise $a^*$ is constant too, and
Lemma~\ref{lem:orders} would force every coordinate to have
zero divisor and hence to be constant.

There are constants $\delta,\delta_j\in\T$ with
\[
 U_N=\delta U_0,\qquad \prod_{j=0}^{N-1}U_j\in\T,\qquad
 p_j^*U_j=\delta_j a^{e_j}\quad(1\le j\le N).
\]
If $p_j$ is nonconstant, then $p_j^*=1-p_j$ and
$U_j=U_{j-1}+\delta_j a^{e_j}$. If $p_j$ is constant,
$U_j$ is a constant multiple of $a^{e_j}$. In the latter case
we can start with this $U_j$ and proceed once around the cycle,
using $U_0=\delta^{-1}U_N$ to pass through the initial index.
Every $U_j$ then belongs to the polynomial ring $\CC[a]$.
Their nonzero constant product makes all of them constant.
So all $p_j=U_{j-1}/U_j$ and $p_j^*$ are constant, impossible
at the index with $e_j=n>0$.

If every $p_j$ is nonconstant, summation gives
\[
 \sum_{j=1}^N\delta_j a^{e_j}=(\delta-1)U_0 .
\]
For $\delta\ne1$ this again puts $U_0$ and then all $U_j$ in
$\CC[a]$, giving the same contradiction. For $\delta=1$ the
coefficient of $a^n$ on the left is nonzero, since this exponent
occurs just once. This contradicts the transcendence of $a$ over
$\CC$. Thus every vertex fiber is finite. By the lifting assertion,
the same is true on the full resultant curve.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:prescribe}]
The matrix $C$ of Lemma~\ref{lem:rank} defines a connected
unweighted quiver. Proposition~\ref{prop:finite} excludes every
vertical component, so $B_C$ is coprime to $X^2-1$ and
$B_C(1,Y)\ne0$. Theorem~\ref{thm:knot} with $n=0$ supplies a
single hyperbolic ribbon knot of volume greater than $V_0$ with
$B_C(M,L)\mid A_K(M,L)$.

For each selected tuple the implicit function theorem gives a
graph $Y=g_{i,v}(X)$ with $g_{i,v}(1)=c_i$. Its derivative at $1$
is $c_i$ times~\eqref{eq:logslope}. Thus all graphs are distinct,
with different slopes at each common point. Each graph annihilates
the full resultant because it lifts, and hence also annihilates
$B_C$. To see what happens upon specialization, put $t=X-1$.
Choose $b_0\in\ZZ$ clearing negative powers of $Y$ in $B_C$.
In $\CC[[t]][Y]$ we have
\[
 \prod_{i,v}\bigl(Y-g_{i,v}(1+t)\bigr)
       \mid Y^{b_0} B_C(1+t,Y),
\]
where the product runs over the selected tuples. Indeed, divide
successively by the monic linear terms. Evaluating at any other
graph shows that it remains a root of the quotient, since the
difference of the two series is nonzero in the domain $\CC[[t]]$,
even if it is not a unit. Setting $t=0$ proves~\eqref{eq:whole}.
This argument also works when different graphs belong to the
same irreducible component.

The exclusion of the lines $M=\pm1$ in Section~\ref{sec:actual}
gives $A_K(\pm1,L)\ne0$. Divisibility gives the graphs and the
multiplicity bounds at $M=1$. The sign twist in
Corollary~\ref{cor:line} reflects these graphs to $M=-1$, reversing
their slopes and preserving their distinctness.
\end{proof}

One may also require distinct \emph{global} irreducible
factors on the knot side. For each $i$ fix one graph $g_{i,v}$ from the proof.
Some irreducible factor $P$ of $B_C$ vanishes identically on that
graph, since the ring of analytic germs is a domain. Consider
$P_j(M,L)=P(M,M^{-j}L)$, $j\in\ZZ$. The factors are irreducible
and pairwise nonassociate. A nontrivial shear preserving the
support difference set would give an infinite orbit of a vector
with nonzero second coordinate, which exists because $P$ has
positive $Y$-width. Also $P_j(1,L)=P(1,L)\ne0$. Under the
identification $(M,L)=(X,X^jY)$ the symbol changes by
$j\{X,X\}$, killed by $2$. Thus Theorem~\ref{thm:integral}
gives torsion on every transformed curve. Choose $m_i$ shifts
for each target, successively avoiding the finitely many
previously chosen factors and all factors of $B_C$. The transformed
graphs at the target have slopes
$g_{i,v}'(1)+jc_i$. Since $c_i\ne0$, one can also avoid the
finitely many previous slopes there.
The product of $B_C$ with all the chosen factors is squarefree
and coprime to $M^2-1$. Corollary~\ref{cor:gm} at $n=0$ therefore
realizes the whole product on one hyperbolic ribbon knot of
arbitrarily large volume.

\section{Examples and sharpness}\label{sec:examples}

We first compute two families in which specialization changes
the geometry of the defining equations. We then examine the
lattice exponents and multiplicities in the edge factorization
and construct a factor attaining~\eqref{eq:order}. Throughout,
$\nu=\one$ unless specified otherwise. We choose the sign of
each resultant to agree with the displayed formula.

\subsection{A connected family with explicit weight factors}\label{sec:connected}

For $\nu\in\ZZ_{>0}^m$ and an integer $f\ge1$, take
$C=I_m+f\nu\nu^{\mathsf T}$ in Corollary~\ref{cor:monomial}.
Each equation reads $1=z_i(1+\epsilon_i\lambda_i(XY^f)^{\nu_i})$.
We show that the full resultant is, up to sign,
\begin{equation}\label{eq:connected}
 Y\prod_i\bigl(1+\epsilon_i\lambda_i(XY^f)^{\nu_i}\bigr)^{\nu_i}-1.
\end{equation}

Use the universal rows $a_0+a_1 z^\nu$ and
$A_i+B_i z_i+D_i z_i(z^\nu)^{f\nu_i}$. Invert $a_0a_1$ and
change variables to $B'_i=B_i+D_i(-a_0/a_1)^{f\nu_i}$.
On this open set the first row makes the other rows linear in the
individual $z_i$, giving
\[
 a_0\prod_i(B'_i)^{\nu_i}+a_1\prod_i(-A_i)^{\nu_i}=0.
\]
In the new variables this is an irreducible equation, linear in
$a_0,a_1$ with coprime coefficients, and its generic point gives
$z_i=-A_i/B'_i$. Undoing the change and clearing the denominator
$a_1^{f\nu^{\mathsf T}\nu}$ leaves a primitive polynomial divisible
by neither $a_0$ nor $a_1$. Indeed, setting $a_1=0$ leaves the term
$a_0\prod_i(D_i(-a_0)^{f\nu_i})^{\nu_i}$, while at $a_0=0$ the second
term survives. This proves irreducibility before localization and
identifies the universal resultant. Substitution gives~\eqref{eq:connected}.

Every term in the product multiplied by $Y$ in~\eqref{eq:connected}
has weight $-1$ for the normal $(f,-1)$, whereas the constant
term has weight zero. Removing the endpoint monomial
$Y(XY^f)^{\sum_i\nu_i^2}$ gives the edge coordinate $T=(XY^f)^{-1}$.
Since $\epsilon_i=(-1)^{1+f\nu_i^2}$, its polynomial is
\[
  \prod_i(T^{\nu_i}+\epsilon_i\lambda_i)^{\nu_i}
   =\lambda^\nu\prod_i
      \bigl(\lambda_i^{-1}T^{\nu_i}-(-1)^{f\nu_i}\bigr)^{\nu_i}.
\]
Here a single edge supplies every weight direction $-e_i$. For
$\nu=\one$ its polynomial is $\prod_i(T+\epsilon_i\lambda_i)$.
The weight exponents on this face are all vertices of the unit cube.
Since the weight exponents are a linear projection of the universal
exponents, the face projecting onto this edge has dimension at least
$m$.

\subsection{A component without a torus lift}\label{sec:nolift}

Take $C=\operatorname{diag}(0,1,0)$ and $\lambda=(2,2,1)$. Then
\[
 z_1=1-2X,\qquad (1-2X)z_2=1,\qquad z_3=1-X.
\]
To compute the full resultant, start with the rows
$a+bz^\one$ and $u_i-v_i z_i$ for $1\le i\le3$. Solving the linear
equations gives $a\prod_i v_i+b\prod_i u_i$. This polynomial is
primitive and irreducible, since the coefficients of $a,b$ are
coprime. It vanishes on a dense open subset of the incidence variety,
so it is the universal resultant up to sign. Substitution yields
\[
 A=(1-2X)Y-(1-2X)(1-X)=(1-2X)(Y-1+X).
\]
There is no solution at $X=1/2$. For $X\ne0,1/2,1$ we have
$z_1z_2=1$ and $Y=z_3=1-X$. The projection of the torus solutions
is therefore dense in the line $Y-1+X=0$, whose edge roots are
$1,1,-1$. The full resultant has the additional root $1/2$ on its
bottom edge and $2$ on its top edge. Thus removing the vertical
component would invalidate the necessity in Theorem~\ref{thm:weights}.

The extra component also carries the obstruction to realization.
At $Y=0$ on the line $X=1/2$ we have
$\partial_{Y=0}\{1/2,Y\}=1/2$. Thus the symbol has infinite order,
and the line cannot be a three-manifold factor. Replacing the two
weights $2$ by a common root of unity $\zeta$ gives instead
\[
 (1-\zeta X)(Y-1+X).
\]
The line $X=\zeta^{-1}$ still has no torus lift. Its symbol
$\{\zeta^{-1},Y\}$ has order exactly the order of $\zeta$, by
bilinearity and the same residue computation. Both components now
occur on a single three-manifold by Theorem~\ref{thm:top}.

This calculation also produces any prescribed positive integer
$f$ as the unique inadmissible shear. Take
\[
 C=f\one\one^{\mathsf T}+\operatorname{diag}(0,1,0),\qquad
 \nu=\lambda=\one,\qquad T=(-1)^fXY^f.
\]
All entries of $C$ are positive. We claim that the full resultant
is associated to $(1-T)(Y-1+T)$ in the Laurent ring.
In the universal system with row zero $a_0+a_1z^\one$, work on
$a_0a_1\ne0$. Replace the common power $(z^\one)^f$ in the
vertex rows $A_i+B_i z_i+D_i z^{C_i}$ by $(-a_0/a_1)^f$. Add $D_i(-a_0/a_1)^f$ to the
constant coefficients in rows $1,3$ and to the linear coefficient
in row $2$, retaining the $D_i$ as independent variables.
This is an invertible change of coefficient coordinates.
The resulting rows are linear as above. The unit ambiguity after
localization specializes to a Laurent unit. The specialized rows
give $z_1=z_3=1-T$ and $(1-T)z_2=1$. In the linear resultant
the two terms are therefore $Y(1-T)$ and $-(1-T)^2$.
This gives the claimed product. The second factor is an irreducible trinomial
in the coordinates $(T,Y)$ and the first factor excludes exactly
$n=f$.

\subsection{Missing monomials on an edge}

In the example of~\cite[(3.19)--(3.20)]{N}, the monomials
along each edge have consecutive exponents.
For a sparse edge, the face restriction in~\cite[Definition~4.2 and
the following remark]{N} preserves the original exponents. The
distinction already matters at the unweighted specialization $\lambda=\one$.

Let $C$ be block diagonal with blocks $I_5$ and
$\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
At $\lambda=\one$ we claim that
\begin{equation}\label{eq:gaps}
  A=Y(1-X)^5(1-X^2)^2-(1-X)^2 .
\end{equation}
Indeed, take rows $a+bz^\one$, $u_i-v_i z_i$ for $1\le i\le5$,
and $u-vz_6-wz_7$, $p-qz_6-rz_7$. Put
$\delta=vr-wq$, $N_6=ur-wp$, $N_7=vp-qu$.
On the open set of invertible systems the last two coordinates are
$N_6/\delta,N_7/\delta$. Clearing denominators gives
\[
  a\delta^2\prod_{i=1}^5 v_i + bN_6N_7\prod_{i=1}^5 u_i .
\]
Again the two coefficients are coprime, since the three minors
$\delta,N_6,N_7$ are distinct irreducible polynomials up to sign.
This is the primitive resultant. Now $v_i=1-X$, $u_i=1$,
$u=v=p=r=1$, $w=q=X$, $a=Y$, $b=-1$, proving~\eqref{eq:gaps}.

Read the top edge in increasing powers of $X$, reversing the
orientation of~\eqref{eq:edge}. The coefficients of
$(1-X)^5(1-X^2)^2$ are
\[
  (1,-5,8,0,-14,14,0,-8,5,-1).
\]
All nine roots, counted with multiplicity, are $1$ or $-1$.
Deleting the two zeros and numbering the remaining coefficients
consecutively gives
\[
  G(T)=1-5T+8T^2-14T^3+14T^4-8T^5+5T^6-T^7.
\]
Since $G(0)=1$ and $G(1/2)=-71/128$, this procedure produces a root
strictly inside the unit circle. The same issue arises with the other
sign convention. Replacing $X$ by $-X$ before deleting the zeros gives
\[
  (1-T)^2(1+T)(1+6T+15T^2+6T^3+T^4).
\]
The four roots of the last factor sum to $-6$, so they cannot all
have modulus one.

\subsection{An edge of unbounded factor degree}

For the equal diagonal family in~\cite[Theorem~7.1]{N}, a single edge
exhibits both the primitive degree and the multiplicities in
Theorem~\ref{thm:factor}. Take $m\ge2$, $\ell=m+1$ and $C=\ell I_m$.
Put $N=\ell^m$, $L=\ell^{m-1}$ and $\Lambda=\prod_i\lambda_i$.
We show that, up to overall sign,
\begin{equation}\label{eq:large}
  \ini_{1,-1}A
  =\Lambda^L X^{mL}Y^N
    \bigl(1-(-1)^m\Lambda^{-1}T^m\bigr)^{m^{m-1}},
       \qquad T=(XY)^{-1}.
\end{equation}
Thus the primitive pair is $(-\one,m)$, and the factor degree $d=m$
is unbounded as $m$ varies.

We first establish the product formula for the generic rows
$a+bz^\one$ and $f_i(z_i)=u_i+v_i z_i+w_i z_i^\ell$.
With $\alpha=(\alpha_1,\ldots,\alpha_m)$ ranging over the $N$
tuples of roots $f_i(\alpha_i)=0$ counted with multiplicity,
the primitive resultant is, up to sign,
\begin{equation}\label{eq:norm}
  \Bigl(\prod_i w_i\Bigr)^L
     \prod_{\alpha}\Bigl(a+b\prod_i\alpha_i\Bigr).
\end{equation}
To see why the denominators cancel, consider the product over
$\alpha$. It is symmetric in the roots of each row separately
and has degree at most $L$ in each individual root.
In expressing it in elementary symmetric functions of one row, at
most $L$ such functions occur in each product, counted with repetition.
Indeed the usual elimination of a leading monomial with decreasing
exponents $c_1\ge\cdots\ge c_\ell$ uses the elementary symmetric
functions to powers $c_1-c_2,\ldots,c_{\ell-1}-c_\ell,c_\ell$.
Their sum is $c_1\le L$, and this subtraction preserves the degree
bound in each root. Thus $w_i^L$ clears the denominators in that
row. The coefficients of $a^N$ and $b^N$ in~\eqref{eq:norm} are
$(\prod_i w_i)^L$ and $\pm(\prod_i u_i)^L$. In particular the
polynomial is primitive and has no factor depending only on the $f_i$.

Where all $u_i w_i$ are nonzero, the vanishing of~\eqref{eq:norm}
is precisely the common-root condition. Its only possible irreducible
factor is therefore $R$. It has multiplicity one because the products
$\prod_i\alpha_i$ are generically distinct. To check this last point,
choose the rows successively with simple nonzero roots. Each new row
must avoid only finitely many ratios $c\ne1$ of earlier products.
For fixed nonzero $u,w$, simultaneous roots $z,cz$ of
$u+vz+wz^\ell$ require
\[
 (1-c)u+(c^\ell-c)wz^\ell=0.
\]
This allows at most finitely many $z$ and hence finitely many $v$.
Avoiding these values and the discriminant proves the claim.

Now take $a=Y$, $b=-1$, $u_i=1$, $v_i=-1$,
$w_i=(-1)^m\lambda_i X$. Set $X=t^m$ and keep $XY$ fixed and
nonzero as $t\to0$. On putting $z_i=\xi_i/t$, the row becomes
\[
 t-\xi_i+(-1)^m\lambda_i\xi_i^{m+1}=0.
\]
At $t=0$ all roots are simple. One branch has $z_i\to1$, and the
other $m$ have $tz_i\to\eta_i$ with $\eta_i^m=(-1)^m/\lambda_i$.
After extracting $Y^N$ in~\eqref{eq:norm}, the factor for a
tuple is $1-T\prod_i(tz_i)$. It tends to one as soon as one of
the chosen roots stays bounded.
Among the other tuples $\prod_i\eta_i$ runs through the $m$th
roots of $(-1)^m/\Lambda$, each $m^{m-1}$ times, since any
$m-1$ choices determine the last one for a prescribed product. Multiplying the factors
$1-T\prod_i\eta_i$ gives~\eqref{eq:large}, since $mL-N=-L$.
The edge has lattice length $m^m$ even when several of its
coefficients vanish.

\subsection{Sharpness of the integral bound}\label{sec:sharp}

Let $k$ be an algebraically closed field of characteristic zero.
Fix positive integers $N,q$ and choose $\alpha\in k^\times$ of
order $Nq$. For $P=X-\alpha$ we have $K_P=k(Y)$.
Bilinearity gives $Nq\{\alpha,Y\}=0$ and the residue
$\partial_{Y=0}\{\alpha,Y\}=\alpha$ has order $Nq$.
Thus the symbol has order exactly $Nq$. We construct this line
with multiplicity $q$ using weights of least common exponent $N$.

For a first example take
$C=\operatorname{diag}(0,1)$, $\nu=(q,q)$ and
$\lambda_1=\lambda_2=\alpha^{-q}$. The universal rows
$a+b(z_1z_2)^q$ and $u_i-v_i z_i$ give the primitive irreducible
resultant $a(v_1v_2)^q+b(u_1u_2)^q$ by the coprimality argument of
Section~\ref{sec:nolift}. Thus
\[
 A_\nu=(1-\alpha^{-q}X^q)^q(Y-1)
\]
up to sign. The inner factor has a simple zero at $X=\alpha$, so
$e_P=q$. We next obtain the same multiplicity with $\nu=\one$ on a
connected quiver.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:integral}]
Set
\[
 v=(1,q+1,2q+1)^{\mathsf T},\quad
 C=vv^{\mathsf T}+\operatorname{diag}(0,1,0),\quad
 \lambda_i=\alpha^{v_i-1}.
\]
Every entry of $C$ is positive. The weights are $1,\alpha^q,\alpha^{2q}$
and have least common exponent $N$. Put
\[
 w=-\alpha z^v,\qquad t=X/\alpha,\qquad L_i=1-tw^{v_i}.
\]
Since $v_i^2\equiv v_i\bmod 2$, the three vertex rows are
\begin{equation}\label{eq:sharp-rows}
 L_1-z_1=0,\qquad 1-z_2L_2=0,\qquad L_3-z_3=0.
\end{equation}

First we show that $X-\alpha$ divides the full resultant. Fix
$t=1$ and any $Y\in k^\times$. Choose $\xi_3=1$,
$\xi_2^q=-1/(\alpha Y)$ and $\xi_1=Y/\xi_2$. For $s\ne0$ put
\[
 z=(s\xi_1,s^{-2}\xi_2,s\xi_3).
\]
Then $z^\one=Y$. Since $v_1-2v_2+v_3=0$,
$z^v=Y\xi_2^q=-1/\alpha$, so $w=1$ and all $L_i$ vanish. Add $s\xi_1,s\xi_3$
to the constant coefficients of rows $1,3$, respectively, and
subtract $s^2/\xi_2$ from the coefficient of $z_2$ in row $2$.
These perturbed rows vanish at $z$. The coefficients specialize at
$s=0$ to the original ones, so the resultant vanishes at
$(\alpha,Y)$. An actual torus solution at $t=1$
would satisfy
\[
 w(1-w^{v_2})^{v_2}
 =-\alpha(1-w)(1-w^{v_3})^{v_3}.
\]
The difference of the two sides has constant term $\alpha\ne0$,
so there are only finitely many possibilities for $w$. Each admissible
root with $L_1L_2L_3\ne0$ determines $Y=L_1L_3/L_2$. Thus the generic point
of the line has no torus lift. By~\eqref{eq:order} the order $Nq$
of its symbol divides $Ne_P$, giving $q\mid e_P$.

For the upper bound on $e_P$ consider the two polynomials in $w$
\[
 h=YL_2-L_1L_3,\qquad J=w L_1^q+\alpha Y^{v_2}L_3^q.
\]
They vanish at a torus solution by~\eqref{eq:sharp-rows} and
$z^v=Y^{v_2}(z_3/z_1)^q$. We claim that the full $A$ divides
$\operatorname{Res}_w(h,J)$ after $X=\alpha t$. To retain all
multiplicities, perform this elimination on the universal rows
\[
 a_0+a_1z^\one,\qquad A_i+B_i z_i+D_i z^{C_i}.
\]
Replace $Y$ by $-a_0/a_1$ and use
\[
 L_i=-\frac{A_i+D_i(-w/\alpha)^{v_i}}{B_i}\quad(i=1,3),\qquad
 L_2=-\frac{B_2+D_2(-w/\alpha)^{v_2}}{A_2}.
\]
On the open set $a_1 B_1 B_3 A_2\ne0$, every common torus root
still gives $h=J=0$. Hence the univariate resultant, cleared of
these denominators, vanishes on a dense subset of the universal
resultant hypersurface. The irreducible equation $R$ of this hypersurface therefore
divides the cleared polynomial. The denominators specialize to
units and the degrees in $w$ remain $v_3+1$ and $qv_3$, respectively.
This proves the claimed divisibility.

Work over $k(Y)[[t-1]]$. The leading coefficients $-t^2$ and
$\alpha Y^{v_2}(-t)^q$ are units. At $t=1$ the only common root
over an algebraic closure of $k(Y)$ is $w=1$. Indeed $w=0$ does
not annul $J$. If all $L_i$ are nonzero, the formulas
$z_1=L_1$, $z_2=1/L_2$, $z_3=L_3$ reconstruct a torus lift,
which is impossible for indeterminate $Y$. If some $L_i$ vanishes,
$h=J=0$ forces all three to vanish, hence $w=1$.

At $(t,w)=(1,1)$ we have $h_w=-v_2Y$ and $h_t=-Y$. Thus $h$ has
a simple formal root $w(t)$ with $w(1)=1$ and $w'(1)=-1/v_2$.
Along this branch
$\frac{d}{dt}L_i(t,w(t))|_{t=1}=-1+v_i/v_2$.
For $i=1,3$ the derivatives are $-q/v_2$ and $q/v_2$,
respectively. Substitution gives
\[
 J(t,w(t))=
 \left(\frac{q}{v_2}\right)^q
 \bigl((-1)^q+\alpha Y^{v_2}\bigr)(t-1)^q
 +O\bigl((t-1)^{q+1}\bigr).
\]
The displayed coefficient is nonzero. After removing $w-w(t)$
from $h$, the remaining factor has resultant with $J$ a unit,
since their reductions have no common root. Multiplicativity now
gives $\ord_{t=1}\operatorname{Res}_w(h,J)=q$. Since $X-\alpha=\alpha(t-1)$ and $A$ divides this resultant, we have
$e_P\le q$. Combined with $q\mid e_P$, this gives $e_P=q$.
\end{proof}

\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop
and check proofs, verify calculations, and draft and revise the
manuscript. The author takes full responsibility for the content of
this paper.

\medskip
\noindent\begin{minipage}{\textwidth}
\small\raggedright
\textbf{Yexu Xing}\\
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}
\end{document}